\documentclass[12pt,letterpaper]{article}
\usepackage[margin=0.87in,includefoot]{geometry}
\usepackage{amsmath,amssymb,graphicx,booktabs,longtable,array,calc}
\usepackage[T1]{fontenc}
\usepackage{float}\usepackage{lmodern,microtype,parskip,xurl,titlesec,fancyhdr}
\usepackage[table]{xcolor}
\usepackage{hyperref,bookmark}
\definecolor{pine}{HTML}{175C60}
\definecolor{mist}{HTML}{EDF4F2}
\titleformat{\section}{\large\bfseries\color{pine}}{}{0pt}{}
\titleformat{\subsection}{\normalsize\bfseries\color{pine}}{}{0pt}{}
\titlespacing*{\section}{0pt}{12pt}{4pt}
\titlespacing*{\subsection}{0pt}{8pt}{2pt}
\AtBeginEnvironment{longtable}{\small\rowcolors{2}{mist}{white}}
\hypersetup{hidelinks,pdftitle={Extended Duration Fields},pdfauthor={Virgil Lee Gattenby}}
\renewcommand{\arraystretch}{1.25}
\title{\textbf{Extended Duration Fields}\\[5pt]\large The Fermata of Recursive Persistence and the Yang–Mills Mass Gap}
\author{Virgil Lee Gattenby\\Independent researcher, Kenai, Alaska, USA\\\href{mailto:lgattenby@gmail.com}{lgattenby@gmail.com}}
\date{18 December 2026 \quad Preprint v2}
\begin{document}
\setlength{\parskip}{6pt plus 1pt minus 1pt}
\setlength{\intextsep}{9pt}
\setlength{\abovedisplayskip}{8pt}
\setlength{\belowdisplayskip}{8pt}

\maketitle
\begin{abstract}

On one open square, we prove a lower bound on the spacing of every pair of ordered energy levels in SU(2) Hamiltonian lattice gauge theory. Insert leading zeros in the character expansion. Every magnetic difference moves with the amplitudes, including the first difference at the boundary. The electric energy rises by a fixed term plus a nonnegative first moment. For coupling \(g>0\) and spacing \(a>0\), the min--max principle gives the following bound for integer indices counted from zero with multiplicity.

\begin{equation}E_{j + k} - E_{j} \geq \frac{g^{2}}{2a}k(k + 2),\quad j,k \geq 0.\end{equation}

We call the guaranteed first increment \(3g^{2}/(2a)\) \emph{One Tension}. At unit coupling and spacing, a Schur complement and exact determinant counts enclose the first gap between \(3.26909918549\) and \(3.26909918555\). For compact connected simple groups, a ground-state comparison gives a positive bound on each fixed finite graph with an excited sector. With the fundamental link energy set to one, the gap is at least \(7/2\) on two adjacent squares at magnetic coefficient \(1/4\). On the periodic lattice of Proposition 9, the signed cross term lowers the vacuum estimate and gives a gap of at least \(4/769\) at coefficient \(1/48\).

\end{abstract}



\par\vfill
\begingroup\footnotesize\setlength{\parskip}{3pt}
\textcolor{pine}{\hrule height .4pt}\vspace{3pt}
\noindent \hyperref[ymhistory]{\textcolor{pine}{\textbf{Version history $\rightarrow$ p. 2}}}\hfill \href{https://hexagonmath.org/2612.12538v1}{\textcolor{pine}{\textbf{Hexagon v1}}}\hfill \href{https://hexagonmath.org/2612.12538}{\textcolor{pine}{\textbf{Current record}}}\hfill \href{https://github.com/TRYX-Relay/TRYX-Research-Ledger/tree/main/extended-duration-fields/}{\textcolor{pine}{\textbf{GitHub archive}}}\par
\noindent \href{https://github.com/TRYX-Relay/TRYX-Research-Ledger/blob/9f721d976cbe1a952d2b5dcc83b0b4daa154dd7a/one-tension/One_Tension.pdf}{\textcolor{pine}{\textbf{One Tension}}}\hfill \href{https://github.com/TRYX-Relay/TRYX-Research-Ledger/blob/9f721d976cbe1a952d2b5dcc83b0b4daa154dd7a/extended-duration-fields/Extended_Duration_Fields_Preprint_v1.pdf}{\textcolor{pine}{\textbf{Preprint v1}}}\hfill \href{https://github.com/TRYX-Relay/TRYX-Research-Ledger/blob/9f721d976cbe1a952d2b5dcc83b0b4daa154dd7a/extended-duration-fields/Extended_Duration_Fields_Preprint_v2.pdf}{\textcolor{pine}{\textbf{Preprint v2}}}\hfill \href{https://github.com/TRYX-Relay/TRYX-Research-Ledger/blob/9f721d976cbe1a952d2b5dcc83b0b4daa154dd7a/extended-duration-fields/One_Tension_v1_9/One_Tension_Reader_v2.md}{\textcolor{pine}{\textbf{MATHIC reader}}}\hfill \href{https://github.com/TRYX-Relay/TRYX-Research-Ledger/blob/9f721d976cbe1a952d2b5dcc83b0b4daa154dd7a/extended-duration-fields/YM6b_2_15_Preprint_v2.html}{\textcolor{pine}{\textbf{YM6b 2.15}}}\par
\endgroup
\clearpage
\begingroup
\small\setlength{\parskip}{0pt}
\makeatletter
\renewcommand\l@section[2]{\noindent\strut#1\dotfill\textbf{#2}\par}
\makeatother
\tableofcontents
\endgroup
\par\vfill\phantomsection\label{ymhistory}
\begingroup\fontsize{9.5}{11}\selectfont\setlength{\parskip}{2pt}
\noindent\textcolor{pine}{\large\bfseries Version history}\hfill 18 December 2026\par
The three-page \emph{One Tension} accompanies v1.5. \emph{Extended Duration Fields} cites v1.8. The v1.9 companion maps the results to nine stages and retains the same Lean source as v1.8.\par
\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lllll@{}}
\rowcolor{mist}\textbf{One Tension}&\textbf{Specification}&\textbf{Replay}&\textbf{Lean 4}&\textbf{Verification}\\
v1.5 & \href{https://github.com/TRYX-Relay/TRYX-Research-Ledger/blob/9f721d976cbe1a952d2b5dcc83b0b4daa154dd7a/one-tension/TRYX_Yang_Mills_Mathic_v1_5.md}{\textcolor{pine}{\textbf{MATHIC}}} & \href{https://github.com/TRYX-Relay/TRYX-Research-Ledger/blob/9f721d976cbe1a952d2b5dcc83b0b4daa154dd7a/one-tension/TRYX_Yang_Mills_Mathic_v1_5.py}{\textcolor{pine}{\textbf{Python}}} & \href{https://github.com/TRYX-Relay/TRYX-Research-Ledger/blob/9f721d976cbe1a952d2b5dcc83b0b4daa154dd7a/one-tension/TRYX_Yang_Mills_v1_5.lean}{\textcolor{pine}{\textbf{Source}}} & \href{https://github.com/TRYX-Relay/TRYX-Research-Ledger/blob/9f721d976cbe1a952d2b5dcc83b0b4daa154dd7a/one-tension/TRYX_Yang_Mills_Receipt_v1_5.json}{\textcolor{pine}{\textbf{Receipt}}}\\
v1.8 & \href{https://github.com/TRYX-Relay/TRYX-Research-Ledger/blob/9f721d976cbe1a952d2b5dcc83b0b4daa154dd7a/extended-duration-fields/One_Tension_v1_8/One_Tension_Mathic_v1_8.md}{\textcolor{pine}{\textbf{MATHIC}}} & \href{https://github.com/TRYX-Relay/TRYX-Research-Ledger/blob/9f721d976cbe1a952d2b5dcc83b0b4daa154dd7a/extended-duration-fields/One_Tension_v1_8/One_Tension_Mathic_v1_8.py}{\textcolor{pine}{\textbf{Python}}} & \href{https://github.com/TRYX-Relay/TRYX-Research-Ledger/blob/9f721d976cbe1a952d2b5dcc83b0b4daa154dd7a/extended-duration-fields/One_Tension_v1_8/One_Tension_v1_8.lean}{\textcolor{pine}{\textbf{Source}}} & \href{https://github.com/TRYX-Relay/TRYX-Research-Ledger/blob/9f721d976cbe1a952d2b5dcc83b0b4daa154dd7a/extended-duration-fields/One_Tension_v1_8/One_Tension_Receipt_v1_8.json}{\textcolor{pine}{\textbf{Receipt}}}\\
v1.9 & \href{https://github.com/TRYX-Relay/TRYX-Research-Ledger/blob/9f721d976cbe1a952d2b5dcc83b0b4daa154dd7a/extended-duration-fields/One_Tension_v1_9/One_Tension_Mathic_v1_9.md}{\textcolor{pine}{\textbf{MATHIC}}} & \href{https://github.com/TRYX-Relay/TRYX-Research-Ledger/blob/9f721d976cbe1a952d2b5dcc83b0b4daa154dd7a/extended-duration-fields/One_Tension_v1_9/One_Tension_Mathic_v1_9.py}{\textcolor{pine}{\textbf{Python}}} & \href{https://github.com/TRYX-Relay/TRYX-Research-Ledger/blob/9f721d976cbe1a952d2b5dcc83b0b4daa154dd7a/extended-duration-fields/One_Tension_v1_9/One_Tension_v1_9.lean}{\textcolor{pine}{\textbf{Source}}} & \href{https://github.com/TRYX-Relay/TRYX-Research-Ledger/blob/9f721d976cbe1a952d2b5dcc83b0b4daa154dd7a/extended-duration-fields/One_Tension_v1_9/One_Tension_Receipt_v1_9.json}{\textcolor{pine}{\textbf{Receipt}}}\\
\end{tabular*}\par
\noindent 18 Dec 2026\hfill \href{https://github.com/TRYX-Relay/TRYX-Research-Ledger/blob/9f721d976cbe1a952d2b5dcc83b0b4daa154dd7a/extended-duration-fields/YM6b_2_15.html}{\textcolor{pine}{\textbf{Original YM6b}}}\hfill \href{https://github.com/TRYX-Relay/TRYX-Research-Ledger/blob/9f721d976cbe1a952d2b5dcc83b0b4daa154dd7a/extended-duration-fields/YM6b_2_15_Preprint_v2.html}{\textcolor{pine}{\textbf{Preprint v2 instrument}}}\hfill \href{https://github.com/TRYX-Relay/TRYX-Research-Ledger/blob/9f721d976cbe1a952d2b5dcc83b0b4daa154dd7a/extended-duration-fields/FINAL_AUDIT_v1_9.md}{\textcolor{pine}{\textbf{v1.9 audit}}}\par
\noindent 20 Dec 2026\hfill \href{https://github.com/TRYX-Relay/TRYX-Research-Ledger/blob/f9f4716bacebaf67d67b4284065bff9455de57bc/README.md}{\textcolor{pine}{\textbf{Palomar package}}}\hfill \href{https://github.com/TRYX-Relay/TRYX-Research-Ledger/blob/f9f4716bacebaf67d67b4284065bff9455de57bc/Challenge.lean}{\textcolor{pine}{\textbf{Challenge}}}\hfill \href{https://github.com/TRYX-Relay/TRYX-Research-Ledger/blob/f9f4716bacebaf67d67b4284065bff9455de57bc/Solution.lean}{\textcolor{pine}{\textbf{Solution}}}\par
\endgroup

\clearpage
\section{A · Which change preserves the field?}\label{intro}

I can double the count without adding a beat.

Tap your foot and count each tap. Now put an “and” halfway between taps. Your elementary school music teacher is watching you.

The measure takes just as long. Now put a fermata over the last note. The score tells us where to hold. The conductor tells us how long. In a field measurement, I want that interval on the record.

Divide a square into four. I can retrace the outside boundary exactly by taking the four small loops in order, with the right connecting paths. What survives the subdivision besides the walk? In particular, what happens to the energy it takes to excite the field?

The nine stages in B.3 follow the same rule. For each reading I record its source, revision, event address, orientation, units and clock. Before I join two readings, I have to show which event they share. Two taps can sound alike and occur a beat apart.

\subsection{A.1 The physical question}

Jaffe and Witten ask for a nontrivial quantum Yang--Mills theory on four-dimensional Euclidean space with a positive mass gap for each compact simple gauge group [1]. For a Hamiltonian with vacuum energy subtracted, a gap excludes all spectral values in a fixed interval immediately above zero. The width must remain positive for the theory under discussion.

In Hamiltonian lattice gauge theory [2], each link carries a group variable. I multiply them in the order I walk the loop. The magnetic term reads that product. The electric term differentiates with respect to the links. One trip around the block gives us both terms of the energy.

\subsection{A.2 Three operations with different consequences}

\textbf{Shift a state.} I keep the Hamiltonian and the graph fixed and put zeros ahead of the SU(2) character amplitudes. The new zero costs nothing magnetically. The electric term charges for the shift.

\textbf{Extend a field.} I hold the clock fixed and allow more sectors in a scalar Fock space. Adding particle energies gives me a positive threshold. I then ask whether the square and the field agree on what can live at that threshold.

\textbf{Change the graph.} I let two squares share a link. The same variable now answers to both loops. To bound the energy I need to know how much the ground state varies over the whole configuration space.

\clearpage\subsection{A.3 Reading the argument}

The guide to the calculations separates the one-square proof from the tests on other systems. To see the shift at work, start with two equal amplitudes. The questions take up the objections, including what happens when two squares share a link.

\section{A.4 · Principal result and related work}\label{main}

\subsection{Level spacing on one open square}

Here \(SU(2)=\{U\in\mathbb C^{2\times2}:U^*U=I,\ \det U=1\}\). The star denotes conjugate transpose. Haar probability assigns total mass one and satisfies \(\int f(AUB)\,dU=\int f(U)\,dU\) for fixed group elements \(A,B\). Product measure integrates each independent link once. Gauge invariance means that changing the frames at the vertices leaves the wavefunction unchanged. In units with \(\hbar=c=1\), \(g>0\) is the coupling and \(a>0\) the lattice spacing.

Take the gauge-invariant Hilbert space of the four-link SU(2) square with product Haar measure. Use the electric and magnetic coefficients \(d = g^{2}/(2a)\) and \(t = 2/\left( ag^{2} \right)\) in the character representation. The magnetic potential is \(2t(1 - W)\), where \(W\) is the normalized fundamental trace.

\textbf{Theorem 1.} For \(g,a > 0\), order the eigenvalues from zero with multiplicity. For all integers \(j,k \geq 0\) the spacing satisfies \(E_{j + k} - E_{j} \geq dk(k + 2)\). In particular every consecutive pair is separated by at least \(3d\).

\textbf{Proof strategy.} The shift by \(k\) places has a range of codimension \(k\). At least \(j + 1\) independent directions in the first \(j + k + 1\) eigenvectors lie in that range. Undoing the shift lowers the Rayleigh quotient on those directions by at least the stated amount. Lemma 1 and the proof account for the boundary term and the form domain.

\subsection{Where the calculation fits}

Kogut and Susskind [2] formulate the Hamiltonian in terms of electric link operators and magnetic loops. Ligterink, Walet and Bishop [3] use a maximal tree to isolate independent variables and treat the one-plaquette problem. Here the tree has three links. The remaining loop is defined up to conjugation.

Jakobs and collaborators [4] compare single-plaquette energies from numerical diagonalization with predictions expressed through Mathieu characteristic values. A comparison of numerical gaps requires matching the electric and magnetic coefficients first. The argument here bounds every ordered spacing directly from the character sequence using the variational principle [5].

\clearpage\subsection{Scope of the extension}

For a graph with shared edges, Theorem 2 uses the variation of the ground state over the graph's configuration space. Its constant can deteriorate with refinement. The shared-link calculation explains where the one-square argument encounters a new term.

\section{B · Objects, readings and retained data}\label{defs}

\subsection{B.1 Quantum states and energy}

\textbf{Definition 1 (physical state).} A link is an oriented edge of the lattice. A link configuration assigns a group element to every oriented edge, with inversion on reversal. A vertex frame change sends a link from \(x\) to \(y\) to \(h_{x}U_{xy}h_{y}^{- 1}\). A physical wavefunction is invariant under these changes and square-integrable in product Haar measure.

\textbf{Definition 2 (gap).} For a self-adjoint Hamiltonian \(H\) bounded below, with normalized unique vacuum \(\Omega\) of energy \(E_{0}\), put \(K = H - E_{0}I\). A gap of at least \(\delta > 0\) means the following inequality holds on the form domain. \begin{equation}\left\| {K^{1/2}v} \right\|^{2} \geq \delta\left\| v \right\|^{2}\quad\text{ for all }\quad v \perp \Omega\end{equation} The infimum on the excited subspace can be a threshold without a normalizable state at the threshold.

\textbf{Definition 3 (centered probe).} For a self-adjoint observable \(W\) with \(\Omega\) in its domain, put \(v = \left( W - \langle\Omega,W\Omega\rangle \right)\Omega\). At Euclidean lag \(T > 0\) the reading is \begin{equation}\begin{aligned}
C_{v}(T) & = \langle v,e^{- TK}v\rangle \\
 & = \int_{0}^{\infty}e^{- T\lambda}\, d\mu_{v}(\lambda).
\end{aligned}\end{equation} Here \(\mu_{v}(B) = \left\| {P_{K}(B)v} \right\|^{2}\) for the spectral projector on a Borel set \(B\) [6]. The weight measures how strongly this probe samples the band.

\subsection{B.2 Three operations used below}\label{terms}

\textbf{Loop recovery.} Given an ordered product and all but one of its factors, solve for the missing factor by multiplying on the appropriate sides. Proposition 1 gives the four-factor calculation.

\textbf{Two-time comparison.} Keep the state and generator fixed. Read the same correlation at two positive lags. Corollary 1 gives the sign of the difference for the square.

\textbf{Unsigned flux.} Integrate the magnitude of the normal energy flux before combining opposite crossings. Section T5 explains the factor of one half.

The alphabetical index defines the terms used in the argument. The same letter may serve a different role after an explicit change of model.

\section{B.3 · How the nine stages fit together}\label{map}

The table separates the finite preparation, the loop identity and the energy estimate. Later stages change the field, the observable or the graph. A result carries over only when its hypotheses hold in the new setting.

\subsection{Reading an energy bound}

Suppose the ground and first excited energies lie in intervals \(\left\lbrack L_{0},U_{0} \right\rbrack\) and \(\left\lbrack L_{1},U_{1} \right\rbrack\). Subtract the upper ground endpoint for the lower bound and the lower ground endpoint for the upper bound. \begin{equation}L_{1} - U_{0} \leq E_{1} - E_{0} \leq U_{1} - L_{0}.\end{equation}

\subsection{What each calculation supplies}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 4\tabcolsep) * \real{0.1448}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 4\tabcolsep) * \real{0.4081}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 4\tabcolsep) * \real{0.4476}}@{}}
\toprule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Stage & Action & Quantity or test \\
T1 & Freeze preparation & Paired readings at one site \\
T2 & Recover the loop & An ordered boundary product \\
T3 & Shift the signed form & A bound for every level spacing \\
T4 & Hold the physical lag & A threshold in a scalar model \\
T5 & Calibrate the witnesses & Signed and unsigned flux \\
T6 & Compare short distances & Ratios at fixed separations \\
T7 & Address the group & A graph-dependent lower bound \\
T8 & Test descent & Invariance under changes of lift \\
T9 & Challenge the floor & Bounds for two coupled examples \\
\end{longtable}

\subsection{Where to look for the proof}

For Theorem 1, the essential steps are the reduction to one character sequence, the shift in Lemma 1 and the dimension count. The numerical enclosure tests the first gap independently.

For Theorem 2, follow the kinetic estimate and the ground-state comparison. The two calculations use different trial spaces.

\clearpage\section{T1 · Freeze preparation}\label{t1}

A drummer can strike the same drum twice, at the same volume, with admirable precision. He has nevertheless struck it twice. Before I look at either loop I give the two events at the same site separate identities. One carries the occupied preparation, the other the empty one. I fix the orientation, update order and rule coupling presence to the field.

\subsection{The return path}

For successive nonzero values \(x_i\) define \(r_i=x_{i+1}/x_i\). Multiplication cancels each intermediate value, so \(\prod_{i=0}^{n-1}r_i=x_n/x_0\). The identity tests arithmetic. We check addresses separately by the rule in T2.

The stored path is \(1 \rightarrow 4 \rightarrow 2 \rightarrow 1\). The successive ratios are \(4,1/2,1/2\) and their product is one. This is a check on the ordered record. Equal numerical values at the ends could also come from an unrelated event, so the checker retains the two event identities.

\subsection{Table 1 · A paired reading}

In the finite SU(2) preparation the occupied arm changes the sign of a designated link by the central element \(- I\). The measured ordered loop meets that link once. A change of vertex frames conjugates the closed product and preserves its normalized trace. These operations make distinct predictions for the same two readings.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 4\tabcolsep) * \real{0.2381}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 4\tabcolsep) * \real{0.3810}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 4\tabcolsep) * \real{0.3810}}@{}}
\toprule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{Event} & \textbf{Original} & \textbf{Changed frame} \\
Empty & \(- 0.03194218614291447\) & \(- 0.03194218614291457\) \\
Occupied & \(+ 0.03194218614291447\) & \(+ 0.03194218614291457\) \\
\end{longtable}

The change of frame shifts each reading by about \(10^{- 16}\), well inside the tolerance of \(10^{- 12}\). I then offered the checker a substitute of exactly the same value. It declined. The code rejects the substitution, an altered fold, either missing arm and an override of the preparation.

\subsection{Why the order of draws matters}

For the polar sampler [7], draw independent uniforms \(x,y\) on \((-1,1)\) until \(0<s=x^2+y^2<1\). Return \((x,y)\sqrt{-2\log(s)/s}\) in that order. Uniform area in the accepted disk gives uniform \(s\) and independent uniform angle. The new radius has tail probability \(e^{-r^2/2}\) for \(r\ge0\), as required for a standard normal pair.

A fixed seed determines the sequence of random words. Two normal samplers can use those words in different orders. I use an ordered polar pair [7] and retain its second coordinate for the next draw. Six reference values check the order before either preparation is scored.

\textbf{What to compare.} Read down either column to see the sign change. Read across either row to test the change of frame. The next construction starts from a Hamiltonian on one open square. The measured numbers above supply none of its coefficients.

\clearpage\begingroup\linespread{.94}\selectfont\setlength{\parskip}{3pt}\setlength{\abovedisplayskip}{4pt}\setlength{\belowdisplayskip}{4pt}\section{T1 · A square becomes a sequence}\label{square}

Orient the four links around an open square. Give each link a matrix in \(\mathrm{\text{SU}}(2)\) and use normalized product Haar measure. Reversing a link replaces its matrix by its inverse. An observer at a vertex may change the local frame. The ordered product \(U\) around the square then changes by conjugation at the starting vertex.

\subsection{One observable}

Three links form a spanning tree. Successive frame changes set those links to the identity and leave one loop up to conjugation. With three links fixed, multiplication and inversion preserve the Haar law of the fourth. The physical space therefore consists of square-integrable class functions of \(U\).

An \(SU(2)\) matrix can be written as a unit quaternion \((\cos\theta,\mathbf n\sin\theta)\) with unit axis \(\mathbf n\). Multiplication preserves lengths, so uniform measure on the unit three-sphere is Haar probability. The sphere of axes at angle \(\theta\) has radius \(\sin\theta\). Its area supplies the factor \(\sin^2\theta\), whose integral on \([0,\pi]\) is \(\pi/2\). A class function is constant under conjugation and depends only on this angle.

Write the eigenvalues of \(U\) as \(e^{\pm i\theta}\) for \(0 \leq \theta \leq \pi\). The class measure is \((2/\pi)\sin^{2}\theta\, d\theta\). In this measure the characters \begin{equation}e_{n}(\theta) = \frac{\sin((n + 1)\theta)}{\sin\theta},\quad n = 0,1,2,\ldots\end{equation} extend continuously and form an orthonormal basis by the sine expansion [14]. The normalized loop \(W = (1/2)\mathrm{\text{Tr}}U = \cos\theta\) acts by \begin{equation}We_{n} = \frac{e_{n - 1} + e_{n + 1}}{2},\quad e_{- 1} = 0.\end{equation}

\subsection{Electric cost and magnetic interaction}

Multiplying by \(\sqrt{2/\pi}\sin\theta\) transports the character basis to the ordinary normalized sine basis on \([0,\pi]\). The neighbor rule follows from \(2\cos\theta\sin k\theta=\sin((k+1)\theta)+\sin((k-1)\theta)\). In the spin convention below the positive link Laplacian on class functions is
\[
-\frac{1}{4\sin^2\theta}\frac{d}{d\theta}\left(\sin^2\theta\frac{d}{d\theta}\right).
\]
Writing \(h=e_n\sin\theta\) turns its action into \(-(h''+h)/(4\sin\theta)\), giving \(n(n+2)e_n/4\). Holding the other links fixed changes the argument by translations or inversion, which preserve the metric.

Use the Hamiltonian lattice convention of [2] with coefficients fixed here. On a spin \(n/2\) character each link contributes the Casimir \((n/2)(n/2 + 1)\). The four links together give \(n(n + 2)\). Put \(d = g^{2}/(2a)\) and \(t = 2/\left( ag^{2} \right)\). Adding the magnetic potential \(2t(1 - W)\) gives \begin{equation}\begin{aligned}
(Hu)_{n} & = \left\lbrack dn(n + 2) + 2t \right\rbrack u_{n} \\
 & \quad - tu_{n - 1} - tu_{n + 1},\quad u_{- 1} = 0.
\end{aligned}\end{equation} The diagonal electric operator is self-adjoint on its maximal domain and has compact resolvent because its entries tend to infinity. The potential lies between zero and \(4t\). Bounded self-adjoint perturbation and the resolvent identity preserve these properties. Thus the ordered levels of Theorem 1 exist.

\textbf{Two indices.} The index \(n\) locates a coefficient in the character basis. The index \(j\) orders an energy eigenvalue. The interaction mixes neighboring characters. The proof in T3 connects the two indices by a dimension count.

\par\endgroup\clearpage\section{T2 · Recover the loop}\label{t2}

Quarter a square with two strokes of a pencil. Walk clockwise around each little square and you'll cover every inside edge twice, once each way. Each outside edge gets one trip. The return trips cancel in pairs once the corresponding factors stand side by side. In a noncommutative group, order matters.

\subsection{Euler's Zipper}

What do I have to keep before I can cancel anything? I keep both comparisons and check that the middle reading comes from the same event in each. In symbols,
\[
 ((a,b),(b',c)),\qquad
 \operatorname{id}(b)=\operatorname{id}(b'),\qquad
 (b-a)+(c-b)=c-a .
\]
Here letters in the subtraction denote readings in the same units. The identity test concerns the underlying record, including its source and revision. The arithmetic alone cannot perform that test. For \(1,4,1\) the net change is zero and the sum of absolute changes is six. For \(1,1,1\) both are zero.

For a path, I replace addition by ordered multiplication. Let \(s_i\) run from the center to the start of outer arc \(A_i\), let \(s_5=s_1\), and put \(U_i=s_iA_i s_{i+1}^{-1}\). A symbol for a path also denotes its ordered matrix product. The adjacent copies must use the same labeled spoke in opposite directions on the same field. Thus
\[
 U_1U_2U_3U_4=s_1 A_1(s_2^{-1}s_2)A_2(s_3^{-1}s_3)
 A_3(s_4^{-1}s_4)A_4s_1^{-1}.
\]
Each parenthesis gives the identity. Replacing a spoke by a different link with an equal matrix could pass this numerical check and fail the path check.

Base the four clockwise loops at the center. Label them \(Q,P,S,R\) in clockwise order. Each loop starts along the spoke where the preceding loop ends. Base the outer walk \(B\) at the center using the first spoke and its reverse. Then \begin{equation}QPSR = B.\end{equation} At each join, a returning spoke cancels the next outward spoke. This leaves the first spoke, the outer boundary and the inverse first spoke.

\subsection{What the four loops contribute}

The ordered product recovers the walk. A second identity measures what the boundary reading leaves out. Set \((U_1,U_2,U_3,U_4)=(Q,P,S,R)\). In real quaternion coordinates let \(F_0=1,\ F_i=F_{i-1}U_i,\ X_i=F_i-F_{i-1}\) and \(\delta(U)=1-\operatorname{Re}U=1-\tfrac12\operatorname{Tr}U\). Here the real part is the scalar quaternion component and the trace uses the matrix representation. Then
\[
\boxed{4\sum_{i=1}^4\delta(U_i)=\delta(B)+
 \tfrac12\sum_{1\le i<j\le4}\|X_i-X_j\|^2.}
\]
Indeed \(\|X_i\|^2=\|U_i-1\|^2=2\delta(U_i)\), since the prefix has unit norm. The steps sum to \(B-1\). Expanding all six squared differences gives \(4\sum_i\|X_i\|^2-\|\sum_iX_i\|^2\). Division by two proves the formula.

Take \(Q=P=-I,\ S=R=I\). The boundary is \(I\), yet the steps are \(-2,2,0,0\) in the scalar coordinate. The left side is 16 and the entire 16 lies in the pair differences. Four identities give the same boundary and zero on both sides. Boundary recovery alone cannot recover this information or establish a continuum energy bound.

\subsection{Proposition 1 · Fourth Witness}

For any group product \(B=LXR\), known ordered blocks \(L,R\) give \(X=L^{-1}BR^{-1}\) by multiplication on the two sides. Here \(L=QP\), so \(L^{-1}=P^{-1}Q^{-1}\). We need the matrices in a common frame. Four scalar traces do not supply these products.

Suppose the recorded data retain \(B,P,Q,R\). The missing child is determined by left and right multiplication in the indicated order. \begin{equation}S = P^{- 1}Q^{- 1}BR^{- 1}.\end{equation} \textbf{Proof.} Insert this expression into \(QPSR\). First \(PP^{- 1}\) cancels, then \(QQ^{- 1}\), and finally \(R^{- 1}R\). Nothing in the argument allows two neighboring factors to commute.

\begin{figure}[H]
\centering
\includegraphics[page=1,width=.94\linewidth]{figures.pdf}
\caption{Substitute the recovered \(S\) into \(QPSR\) and read from left to right. Each highlighted pair cancels in place. Only after \(P\) and its inverse cancel do \(Q\) and its inverse become neighbors.}
\end{figure}

\subsection{A finite challenge}

On a \(128 \times 128\) square the numerical test checks every parent across seven levels. The count is \begin{equation}64^{2} + 32^{2} + 16^{2} + 8^{2} + 4^{2} + 2^{2} + 1 = 5461.\end{equation}

\subsection{What recovery gives us}

For the specified exchange, check that the reduced free word changes. A special choice of group elements could give the same matrix to two distinct words, which explains why the test retains the labels.

I can now give a faithful account of the walk. How likely was I to find that field inside the square? For that I need a probability law. The next walk begins one step to the left of zero.

\clearpage\section{T3 · Shift the signed form}\label{t3}

We now prove Theorem 1 for the Hamiltonian derived in T1. The boundary difference is the first term to check. The form domain consists of sequences satisfying \(\sum_{n \geq 0}\left( 1 + n^{2} \right)|u_{n}|^{2} < \infty\). With \(u_{- 1} = 0\), the energy form is \begin{equation}\begin{aligned}
q(u) & = d\sum_{n \geq 0}n(n + 2)|u_{n}|^{2} \\
 & \quad + t\sum_{n \geq - 1}|u_{n + 1} - u_{n}|^{2}.
\end{aligned}\end{equation} Expanding the second sum gives \(2t\left\| u \right\|^{2} - 2t\operatorname{Re}\sum_{n \geq 0}\overline{u_{n}}u_{n + 1}\). This cross term retains the signs and phases responsible for cancellation.

\subsection{Lemma 1 · Exact shift accounting}

Inserting \(k\) leading zeros preserves the magnetic energy. The electric increase is the guaranteed shift cost plus a nonnegative first moment.

\textbf{Proof.} Let \(S^{k}\) insert \(k\) leading zeros. It is an isometry onto the sequences whose first \(k\) entries vanish. In the difference sum, the edge from zero to \(u_{0}\) moves from position \(- 1\) to \(k - 1\). All preceding differences vanish. Every subsequent pair moves intact. The magnetic sum is therefore unchanged.

For the electric term, \((n + k)(n + k + 2) - n(n + 2) = k(k + 2) + 2kn\). Hence \begin{equation}\begin{aligned}
q\left( S^{k}u \right) - q(u) & = dk(k + 2)\left\| u \right\|^{2} \\
 & \quad + 2dk\sum_{n \geq 0}n|u_{n}|^{2}.
\end{aligned}\end{equation} The last term is the retained remainder. Convergence follows from the form domain. Removing the inserted zeros recovers the original state on the range of the shift.

\subsection{Theorem 1 · Ordered energy spacing}
For the one-square Hamiltonian of T1 with \(g,a>0\), its ordered eigenvalues satisfy \(E_{j+k}-E_j\ge dk(k+2)\) for all integers \(j,k\ge0\), where \(d=g^2/(2a)\). In particular \(E_1-E_0\ge 3d>0\).

\textbf{Proof.} For a semibounded self-adjoint operator with compact resolvent and form domain \(\mathcal D\), the variational rule [5] reads
\[
 E_j=\inf_{\substack{V\subset\mathcal D\\\dim V=j+1}}
 \ \sup_{0\ne u\in V}\frac{q(u)}{\|u\|^2}.
\]
Every such space contains a nonzero vector orthogonal to the first \(j\) eigenvectors. Its quotient is at least \(E_j\). The first \(j+1\) eigenvectors together attain the bound. A fixed shift and its inverse on the range preserve the weighted summability in (11), since \(1+(n+k)^2\) and \(1+n^2\) bound each other up to constants depending on \(k\).

Let \(F\) be the span of the first \(j + k + 1\) orthonormal eigenvectors. The range of \(S^{k}\) has codimension \(k\). Its intersection with \(F\) has dimension at least \(j + 1\), since vanishing of the first \(k\) coordinates imposes at most \(k\) linear conditions.

Pull this intersection back by the inverse shift on its range. For every nonzero vector \(u\) in the resulting trial space, Lemma 1 gives \begin{equation}\begin{aligned}
\frac{q(u)}{\left\| u \right\|^{2}} & \leq \frac{q\left( S^{k}u \right)}{\left\| {S^{k}u} \right\|^{2}} - dk(k + 2) \\
 & \leq E_{j + k} - dk(k + 2).
\end{aligned}\end{equation} The min--max principle [5] bounds \(E_{j}\) above by the largest quotient on any such \((j + 1)\)-dimensional subspace. Rearranging proves the claim. Thus \(E_{1} - E_{0} \geq 3d > 0\). \(\square\)

\section{T3 · A shift you can check by hand}\label{worked}

Put two equal amplitudes side by side. Set \(u = (1,1,0,\ldots)/\sqrt{2}\) and \(Su = (0,1,1,0,\ldots)/\sqrt{2}\). With \(g = a = 1\) we have \(d = 1/2\) and \(t = 2\). The shared edge reads zero. Each exposed end contributes \(1/2\) to the difference sum.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 6\tabcolsep) * \real{0.3408}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 6\tabcolsep) * \real{0.2199}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 6\tabcolsep) * \real{0.2199}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 6\tabcolsep) * \real{0.2199}}@{}}
\toprule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{State} & \textbf{Electric} & \textbf{Magnetic} & \textbf{Total} \\
\(u\) & \(3/4\) & \(2\) & \(11/4\) \\
\(Su\) & \(11/4\) & \(2\) & \(19/4\) \\
\textbf{Change} & \(2\) & \(0\) & \(2\) \\
\end{longtable}
\begin{figure}[H]
\centering
\includegraphics[page=2,width=.94\linewidth]{figures.pdf}
\caption{The copper edge moves one index to the right. Each raised point has amplitude \(1/\sqrt{2}\). The boundary at \(- 1\) stays fixed. Both profiles have the same two nonzero differences.}
\end{figure}
The increase is \(3/2\) guaranteed plus \(1/2\) left over. Splitting the pair exposes two ends and charges me \(2\) extra in magnetic energy.

\subsection{Corollary 1 · A measurable excitation}

The Persistence Candle compares strengths of one observable at matched addresses. For resolved positive denominators,
\[
 r_{ab}=C_b/C_a,\qquad r_{ac}=r_{ab}r_{bc},\qquad
 C_a-C_b=C_a(1-r_{ab}).
\]
The middle reading must be shared. A drop of two from four retains one half. The same drop from ten retains four fifths. Below we use \(C_a=C(T)\) and \(C_b=C(2T)\). The proof reports a drop. Divide by \(C(T)>0\) to recover the dimensionless retention. An unresolved denominator leaves the ratio unresolved.

Let \(\Omega\) denote the normalized vacuum and set \(v = \left( W - \langle\Omega,W\Omega\rangle \right)\Omega\). This vector is orthogonal to the vacuum. It cannot vanish. Otherwise \(\Omega\) would be supported on a level set of \(\cos\theta\), which has zero class measure.

For Euclidean time \(T > 0\), define \(C(T) = \langle v,e^{- T\left( H - E_{0} \right)}v\rangle\). Write \(\delta_{j} = E_{j} - E_{0}\) and let \(\psi_{j}\) be the normalized energy eigenvectors. The spectral expansion yields \begin{equation}\begin{aligned}
 & C(T) - C(2T) \\
 & \quad = \sum_{j \geq 1}|\langle\psi_{j},v\rangle|^{2}e^{- T\delta_{j}}\left( 1 - e^{- T\delta_{j}} \right) > 0.
\end{aligned}\end{equation} At least one weight is positive. Theorem 1 also gives \(C(T) \leq e^{- 3dT}\left\| v \right\|^{2}\). Both readings use the same observable, state and clock. I call this the \emph{Persistence Candle}.

\textbf{What the example measures.} The two-unit change above compares trial states. The first gap compares eigenvalues. The interval calculation computes that gap independently to test the analytic bound.

\clearpage\section{T3 · Bounding the part left out}\label{interval}

At \(g = a = 1\) I stopped at 18 character coordinates. The sequence kept going. Here's how I bound what comes back across the cut.

\subsection{Proposition 2 · Bounds on the eigenvalue count}

The number of levels below a trial energy is bracketed by the negative counts of two finite matrices when the omitted tail lies strictly above the trial energy.

Write \(A\) for the compression of the Hamiltonian to its first \(M\) coordinates, and \(D\) for the compression to the remaining tail. For a trial energy \(x\) choose \(M\) so that \(b = dM(M + 2) - x > 0\). Positivity of the magnetic potential implies \(D - xI \geq bI\). Only one edge of strength \(t\) crosses the cut.

\textbf{Proof.} Completing the square in the tail leaves a positive form and a finite Schur complement \(B(x)\). With \(P\) the projection onto the last retained coordinate, \begin{equation}A - xI - \left( \frac{t^{2}}{b} \right)P \leq B(x) \leq A - xI.\end{equation} To see the correction, write \(J\) for the block mapping the tail into the retained space and \(D_x=D-xI\). Replacing the tail variable \(y\) by \(y+D_x^{-1}J^*u\) leaves
\[
 B(x)=A-xI-JD_x^{-1}J^*,\qquad JJ^*=t^2P .
\]
The new tail form is positive, so all negative directions are counted by this finite block. The inverse lies between zero and \(I/b\), proving the two bounds. [15]

Negative counts bound the number below \(x\) from below (right matrix) and above (left matrix).

\subsection{Reproduce the count}

Eliminating one coordinate at a time gives diagonal pivots \(p_r/p_{r-1}\) when the preceding determinants are nonzero. Each negative pivot contributes one negative direction by completing a square. This explains the sign count. The recurrence follows by expanding the tridiagonal determinant along its last row.

The leading determinants start at \(p_{0} = 1\), \(p_{1} = 2t - x\) and obey \begin{equation}\begin{aligned}
p_{r + 1} & = \left( dr(r + 2) + 2t - x \right)p_{r} \\
 & \quad - t^{2}p_{r - 1}\quad(r \geq 1).
\end{aligned}\end{equation} For the left matrix replace the last determinant by \(p_{M} - \left( t^{2}/b \right)p_{M - 1}\). Count sign changes starting at \(p_{0}\). An internal zero has neighbors of opposite sign, so omitting it preserves the count. The calculation requires nonzero final determinants at the test endpoints and uses exact scaled integers.

\textbf{Certified intervals at unit coupling and spacing.} The ground energy lies between \(2.33323628208\) and \(2.33323628211\); the first excited energy lies between \(5.60233546760\) and \(5.60233546763\). The certified gap is reported in the abstract.

For \(\lbrack 0,1\rbrack\) and \(\lbrack 2,3\rbrack\), equation (4) guarantees one unit. A proposed floor of \(1.5\) fails.

\clearpage\section{T4 · Hold the physical lag}\label{t4}

For a clock with reference duration \(\tau>0\) the Standard Pulse count is \(N_{ab}=(t_b-t_a)/\tau\). The same clock and reference give \(N_{ac}=N_{ab}+N_{bc}\). In the example below one lattice time step has duration \(a\) in natural units. At fixed physical reference \(\tau\), \(T/\tau\) stays constant even when the lattice count changes.

Take the tap as our standard pulse. At spacing \(a\), a separation of \(n\) ticks gives \(T = na\). Halve the spacing and count \(2n\) ticks to get the same \(T\). Keep the probe, plane and physical support fixed. We have doubled the count and held the interval fixed. Now we can ask how much of the signal persists over that interval.

\subsection{Proposition 3 · The scalar threshold}

The generator defined here has a unique vacuum and gap \(m_{\ast}\) for a nonempty family of prime labels.

\subsection{Proof of Proposition 3}

On spacetime \({\mathbb{R}}^{1,3}\) take species with labels \(q\) and primes \(p_{q}\). Give each species mass \(m_{q} = \log p_{q}\) and amplitude \(\alpha_{q} = p_{q}^{- 1/2}\). Here the logarithm is natural. Retain distinct labels even when two primes coincide. Write \(u^{0} = \sqrt{1 + |v|^{2}}\) and \(u = \left( u^{0},v \right)\). The one-particle space is the direct sum of the shell spaces \(L^{2}\left( d^{3}v/u^{0} \right)\). Use its symmetric Fock space, with vacuum \(\Omega_{F}\).

On a sector of \(n\) particles the generator \(K_{F}\) multiplies by \(\sum_{i}m_{q_{i}}u_{i}^{0} \geq nm_{\ast}\), where \(m_{\ast} = \min\limits_{q}m_{q}\). This gives the bound on every occupied sector and hence on their orthogonal sum. Packets in a least-mass species concentrated near \(v = 0\) approach the threshold.

\subsection{Corollary 2 · A Persistence Candle}

The flat chart maps a shell wavefunction \(h\) to \(f=h/\sqrt{u^0}\). Thus \(\int|h|^2d^3v/u^0=\int|f|^2d^3v\). This is why the packet calculation uses ordinary volume. Here \(x_+=\max(x,0)\).

Choose the prime 2. In the flat momentum chart use the normalized packet \(f(v) = (3/2)^{3/2}\prod_{i = 1}^{3}\left( 1 - |v_{i}| \right)_{+}\). Each squared one-dimensional tent integrates to \(2/3\). On the support, \(s = 2^{- u^{0}}\) lies in \(\lbrack 1/4,1/2\rbrack\). The function \(s(1 - s)\) increases on this interval and reaches its minimum at \(s = 1/4\). For \(C(T) = \langle f,e^{- TK_{F}}f\rangle\), \begin{equation}C(1) - C(2) = \int|f(v)|^{2}s(1 - s)\, d^{3}v \geq \frac{3}{16}.\end{equation} With 64 steps per unit, normalizing the squared samples to unit sum gives 0.45613705 at time one and 0.20898704 at time two. Their difference is about 0.24715001. The bound is analytic.

\clearpage\subsection{Proposition 4 · Spectral obstruction to direct identification}

The square has positive-energy eigenvectors. In each occupied scalar sector, fixing all but one momentum leaves a sphere, a point or the empty set at any given energy. Each has measure zero. An injective linear map intertwining the two time evolutions would preserve eigenvectors, so no such map exists.

\textbf{Why the distinction matters.} A packet can have energy as close to the threshold as I like. To sit exactly at the threshold it would have to concentrate at a single momentum. That point has zero measure, so it cannot carry a normalized packet.

\section{T4 · The scalar field and its threshold}\label{field}

The energy bound of Proposition 3 applies on the full Fock space. For finite occupation and species cutoffs, let \(J\) embed the retained space in a larger one. The generator reduces the old space. Each new sector costs at least \(m_{\ast}\), giving \begin{equation}K_{\text{larger}} \geq JK_{\text{old}}J^{\ast} + m_{\ast}\left( I - JJ^{\ast} \right).\end{equation} Truncating convergent nonnegative energy sums approximates every form-domain vector. This proves the collective lower bound by passage to the completion.

\subsection{Locality and joint readings}

A Schwartz test and its derivatives decay faster than every inverse power. Use \(\widehat f(p)=\int e^{i(p^0x^0-\mathbf p\cdot\mathbf x)}f(x)\,d^4x\) and evaluate at \(p=m_qu\). The symmetric Fock space is \(\bigoplus_{n\ge0}\operatorname{Sym}^n\mathcal H_1\) for the one-particle space \(\mathcal H_1\). The zero sector is the vacuum line. Creation by \(h\) maps an \(n\)-particle vector \(w\) to \(\sqrt{n+1}\operatorname{Sym}(h\otimes w)\), where Sym averages permutations. Its adjoint annihilates. On finite sectors their commutator is \([a(h),a^*(k)]=\langle h,k\rangle I\), since the terms removing an original particle cancel and only removal of the new particle remains.

For a Schwartz test function \(f\) on spacetime, restrict its Fourier transform to the future shell of species \(q\) and multiply by \(\alpha_{q}\). Denote that vector by \(k_{q}f\), supported only in component \(q\). On finite-particle vectors use \begin{equation}\Phi_{q}(f) = a^{\ast}\left( k_{q}f \right) + a\left( k_{q}\overline{f} \right).\end{equation} The shell norm is bounded by a Schwartz seminorm because sufficiently high inverse powers of momentum are integrable. On sector \(n\), creation and annihilation have norm bounds \(\sqrt{n + 1}\) and \(\sqrt{n}\) times the one-particle norm. These estimates give operator-valued tempered distributions for finite sums of labels.

For real tests of one species the commutator is proportional to the difference of the two frequency shells. Its Klein--Gordon initial data are supported at the origin. Finite propagation speed confines it to the light cone, so fields at spacelike separation commute. Commuting annihilators to the right gives the ordered Wick pairings. Positivity follows from the norm squared of a polynomial applied to the vacuum.

\subsection{What a threshold looks like}

\begin{figure}[H]
\centering
\includegraphics[page=3,width=.94\linewidth]{figures.pdf}
\caption{Each spectrum starts at the vacuum. Beyond the gap, the square has discrete levels while the scalar field fills an interval. The aligned thresholds indicate no numerical equality.}
\end{figure}

\clearpage\section{T5 · Calibrate the witnesses}\label{t5}

A zero on the meter can mean that no energy crossed the surface, or that as much crossed one way as the other. The same steady field gives me both readings. Put a charge and a magnetic dipole at the center and work on the shell \(0 < b \leq r \leq R\) to exclude the singularity.

\subsection{Electricity, magnetism and SPOOL}

This use of SPOOL measures paired classical crossings over duration \(T\). Place a charge \(q\) and a magnetic dipole \(\mathbf m\) at the origin. For \(r>0\), with radial unit vector \(\hat{\mathbf r}\), the vacuum fields are
\[
 \mathbf E=\frac{q\hat{\mathbf r}}{4\pi\varepsilon_0 r^2},\qquad
 \mathbf B=\frac{\mu_0}{4\pi r^3}
 [3(\mathbf m\cdot\hat{\mathbf r})\hat{\mathbf r}-\mathbf m].
\]
The radial term drops out of the cross product. On a plane containing the axis, take unit normal \(\mathbf n\), angle from the axis \(\theta\), and \(dA=r\,dr\,d\theta\) with \(0<b\le r\le R\). Opposite halves have equal magnitude. Halving the unsigned sum counts one passage only under this pairing. This calibration alone supplies no quantum energy operator.

In SI vacuum [8] the Poynting vector is \(\mathbf{S} = \mathbf{E} \times \mathbf{B}/\mu_{0}\). Substitution of the radial Coulomb field and the dipole field gives \begin{equation}\mathbf{S} = \frac{q\left( \mathbf{m} \times \hat{\mathbf{r}} \right)}{16\pi^{2}\varepsilon_{0}r^{5}}.\end{equation} The radial component vanishes everywhere, so nothing crosses a concentric sphere. Now take a planar annulus through the dipole axis. Energy crosses one half in one direction and the other half in the opposite direction. Add the signed readings and I have my second zero. For SPOOL I take half the integral of the absolute flux over the full annulus to count the crossing once. \begin{equation}\begin{aligned}
G & = \frac{T}{2}\int|\mathbf{S} \cdot \mathbf{n}|\, dA \\
 & = \frac{|q||\mathbf{m}|T}{24\pi^{2}\varepsilon_{0}}\left( b^{- 3} - R^{- 3} \right).
\end{aligned}\end{equation}

The angular integral is four and the radial integral is \(\left( b^{- 3} - R^{- 3} \right)/3\). This fixes a classical calibration in joules. It also specifies the detector geometry needed to reproduce it.

\clearpage\subsection{Signed readings and spectral bands}

For two filtered vectors \(x,y\), the squared norm of their sum is \(\left\| x \right\|^{2} + \left\| y \right\|^{2} + 2\operatorname{Re}\langle x,y\rangle\). Opposite vectors cancel even when both individual readings are large. Keeping the cross term is essential.

\subsection{Proposition 5 · Bandwidth and accuracy}

If every band has width at most the reciprocal lag, the endpoint estimates differ by at most a factor of \(e\).

\textbf{Proof of Proposition 5.} For a fixed probe let \(m_{k}\) denote its spectral weight in a disjoint band with edges \(l_{k},r_{k}\). At lag \(u > 0\) the contribution lies between \(e^{- ur_{k}}m_{k}\) and \(e^{- ul_{k}}m_{k}\). If every width is at most \(1/u\), then \begin{equation}\begin{array}{r}
e^{- 1}W \leq C_{\text{low}} \leq W, \\
W = \sum_{k}e^{- ul_{k}}m_{k}.
\end{array}\end{equation} A band can be full of modes and scarcely register on the probe. The uniformity criterion depends on the weight the probe gives each band.

\textbf{A band you can check by hand.} At lag 2, take a band from 1 to 1.5. Its two endpoint weights are exp(\ensuremath{-}2) and exp(\ensuremath{-}3). Their ratio is exactly \(e\). Halve the width at the same lag and the ratio falls to \(\sqrt{e}\).

\clearpage\section{T6 · Compare short distances}\label{t6}

The scalar construction also gives local fields. Restrict a spacetime test function's Fourier transform to \(m_{q}u\), multiply by \(\alpha_{q}\) and combine creation and annihilation operators. For finite label sums the commutator is a sum of causal scalar commutators. Wick pairings give joint vacuum correlations. For Wick contractions in the vacuum, see also [16]

\subsection{Proposition 6 · A finite time identity}

Write \([A,B]=AB-BA\). For square faces the site assignment is
\[
 h_x=\tfrac12\sum_{l\ni x}T_l+\tfrac14\sum_{p\ni x}V_p .
\]
The kinetic terms commute with one another and the potentials act by multiplication. In the mixed terms \([V_p,T_l]=-[T_l,V_p]\). This accounts for the minus sign below.

For a gauge Hamiltonian \(H = \sum_{l}T_{l} + \sum_{p}V_{p}\) allocate half a link energy to each endpoint and a quarter of a face energy to each corner. The resulting site energies \(h_{x}\) sum to \(H\). Put \(I_{lp} = i\left\lbrack T_{l},V_{p} \right\rbrack\). On the smooth common core, \begin{equation}i\left\lbrack H,h_{x} \right\rbrack = \sum_{l \subset p}\left( \frac{1}{4}\mathbf{1}_{x \in p} - \frac{1}{2}\mathbf{1}_{x \in l} \right)I_{lp}.\end{equation} \textbf{Proof.} Only incident kinetic and potential terms contribute. Each coefficient sums to zero over the sites. The prism control checks 84 incidences on 21 faces and detects a missing corner share. The finite time identity concerns the Hamiltonian generating these translations.

\subsection{Three readings, one observable}

For a connected correlation \(C\) set \(F(r) = r^{8}C(r)\). Wherever the denominators are nonzero, put \(D(r) = 256C(2r)/C(r)\). Then \begin{equation}D(r)D(2r) = 4^{8}\frac{C(4r)}{C(r)}.\end{equation} The two intervals share one reading. That is what lets me cancel the middle term. The numerical test checks twelve triples, then substitutes a different middle reading to see whether the check catches it. With two distances I'd never get to ask.

\clearpage\subsection{A discriminator at short distances}

Here \(r>0\) is physical separation and \(\Lambda>0\) has inverse-length units. The ratio is \(F(2r)/F(r)\). If a different reading \(\widetilde F(2r)\) enters the second denominator, the product acquires the factor \(F(2r)/\widetilde F(2r)\). Even equal numerical values require the same recorded insertion. The coefficient below is a stipulated comparison target from the research record, section 5.5. Only the implication of that target is used.

The stress-trace target in the comparison below has \(L^{2}F(r) \rightarrow 3d_{A}/\pi^{4}\) for \(L = \log(1/(r\Lambda))\) and adjoint dimension \(d_{A}\). Thus \(F\) tends to zero. For a scalar species put \(z = mr\). Radial integration on the positive energy shell with \(s = mru^{0}\) gives \begin{equation}W_{E}(r) = \frac{4\pi\alpha^{2}}{m^{2}r^{2}}\int_{z}^{\infty}e^{- s}\sqrt{s^{2} - z^{2}}\, ds.\end{equation} Since \(s - z \leq \sqrt{s^{2} - z^{2}} \leq s\), the integral lies between \(e^{- z}\) and \((1 + z)e^{- z}\). Both tend to one. For the scalar Wick fourth power, pairing gives \(24W_{E}(r)^{4}\) and the scaled limit is \(24\left( 4\pi\alpha^{2}/m^{2} \right)^{4} > 0\) in the same recorded scalar convention.

Both ratios can approach one. If I quit there, I have a tie. The scaled limits separate them. No fixed nonzero multiplier turns this scalar fourth power into the prescribed stress trace.

\section{T6 · Which observable did the test measure?}\label{channels}

Which observable was on the other end of the meter? The compact prism in the numerical example gives me two separations, 2 and 4 in lattice units. At weak coupling the limiting ratios for the two channels land in disjoint intervals.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 2\tabcolsep) * \real{0.4138}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 2\tabcolsep) * \real{0.5862}}@{}}
\toprule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Table 2 · Prism channel & Enclosed limiting ratio \\
Plane response & 0.160743745032 to 0.160743745033 \\
Full trace & 0.13817398123 to 0.13817398141 \\
\end{longtable}

The separation of the intervals rules out exchanging these channels in that comparison. A third separation would be needed to test the composition identity of T6 on this prism.

\subsection{A separated Gaussian calculation}

Wick ordering removes contractions within one insertion. For a centered Gaussian pair only cross pairings remain between two such powers. Four matched factors give \(4!=24\) pairings. Two squares have two full pairings and \(2\cdot2=4\) ways to contract one pair. Independent colors contribute only when their labels agree. This counting assumes Gaussian statistics.

Take a reference covariance per color \(G(r) = 1/\left( \pi^{2}r^{4} \right)\) and the Wick-ordered field \(O = \sum_{b}:\left( B^{b} \right)^{2}:\). Separate the arguments symmetrically by \(r\) along direction 3. Double contraction gives \(2d_{A}G^{2}\). Single contraction gives \(4G\) times the bilocal Wick product. Taylor expansion about the midpoint cancels the odd terms. Write \begin{equation}Q_{6} = \sum_{b}\left( :B^{b}\partial_{3}^{2}B^{b}: - :\left( \partial_{3}B^{b} \right)^{2}: \right).\end{equation} With all other insertions smeared a fixed positive Euclidean distance away, the contractions are smooth near the midpoint. The bilocal second-order term is \(r^{2}Q_{6}/4\). The fourth-order remainder stays bounded after multiplication by \(G\). Thus in these separated tests \begin{equation}\begin{aligned}
O\left( y_{+} \right)O\left( y_{-} \right) & = \frac{2d_{A}}{\pi^{4}r^{8}}I + \frac{4}{\pi^{2}r^{4}}O(y) \\
 & \quad + \frac{1}{\pi^{2}r^{2}}Q_{6}(y) + O(1).
\end{aligned}\end{equation} The 625 polynomial controls in the calculation test the coefficient and parity. Smoothness supplies the remainder estimate.

\subsection{Two clocks}

Gauge-covariant smoothing introduces a flow time with units of length squared [9]. The Euclidean correlation lag has units of length in the chosen convention. Matching a stress tensor requires separate coefficients for the traceless tensor and the vacuum-subtracted scalar [10]. A single plane measurement leaves that matching undetermined.

\section{T7 · Address the group}\label{t7}

Take a compact connected simple group \(G\) and a finite connected graph with at least one edge. Use the gauge-invariant subspace on \(X = G^{E}\) with product Haar measure. Shared links have one variable each.

For a faithful finite-dimensional unitary representation \(\rho\), set \(W_{p} = \operatorname{Re}\operatorname{tr}\rho(U_{p})/\dim\rho\). With a bi-invariant metric, put \(C_{e} = - \Delta_{e}\) and take \begin{equation}\begin{aligned}
H & = \sum_{e}a_{e}C_{e} + \sum_{p}b_{p}\left( 1 - W_{p} \right), \\
 & \quad a_{e} > 0,\quad b_{p} \geq 0.
\end{aligned}\end{equation}

The potential is bounded. Ellipticity on the compact product gives compact resolvent. A nonnegative minimizing state is smooth and strictly positive by elliptic regularity and the strong maximum principle. Write it as \(\psi\) and its energy as \(E_{0}\).

\clearpage\subsection{Theorem 2 · Finite-graph comparison}

The physical gap is at least \({\gamma(m/M)}^{2}\) if the physical space has excited states.

\textbf{Proof.} Expand the energy of \(\psi f\) and integrate the cross terms by parts. The equation \(H\psi = E_{0}\psi\) cancels the potential and leaves \begin{equation}\langle\psi f,\left( H - E_{0} \right)\psi f\rangle = \int_{X}\psi^{2}\sum_{e}a_{e}|\nabla_{e}f|^{2}\, dx.\end{equation} Closure extends the identity from smooth functions to the form domain. Zero energy forces \(f\) constant. Uniqueness and positivity make the normalized ground state invariant under vertex frames.

Put \(m = \min\limits_{X}\psi > 0\), \(M = \max\limits_{X}\psi\), and let \(\lambda_{G}\) be the first positive group Casimir eigenvalue. Product eigenvalues add. The flat kinetic gap is \(\gamma = \lambda_{G}\min\limits_{e}a_{e}\). For any probability weight \(w\), put \(\operatorname{Var}_w(f)=\inf_c\int |f-c|^2w\,dx\). The minimizing constant is the weighted mean. Expand in product eigenfunctions. Every nonconstant mode pays at least \(\gamma\), since one link is excited. Therefore
\[
 \int\psi^2\sum_e a_e|\nabla_e f|^2\,dx
 \ge m^2\gamma\operatorname{Var}_1(f)
 \ge (m/M)^2\gamma\operatorname{Var}_{\psi^2}(f).
\]
For \(\psi f\perp\psi\) the last variance equals \(\|\psi f\|^2\).

Weighted variance is at most \(M^{2}\) times flat variance, by minimizing over constants. The energy is at least \(m^{2}\) times the flat energy. Hence \begin{equation}\Delta_{G,\Gamma} \geq \gamma\left( \frac{m}{M} \right)^{2} > 0.\end{equation} This reaches every physical excited state on the chosen graph. Change the graph and both the ratio and the kinetic coefficients can change with it.

\section{T8 · Test descent}\label{t8}

Write \(G = \widetilde{G}/Z_{0}\) for a central quotient of the simply connected cover. A representation descends precisely when every element of \(Z_{0}\) acts trivially. This includes the classical families A, B, C and D and the exceptional types \(G_{2},F_{4},E_{6},E_{7},E_{8}\).

\clearpage\subsection{Proposition 7 · Independent lifts}

For a finite central kernel \(Z\) and a lift \(U\), every other lift is \(zU\) with \(z\in Z\). For one representative per edge, the precise test on a function \(f\) is
\[
 f((z_eU_e)_e)=f((U_e)_e)\quad\text{for every }(z_e)_e\in Z^E .
\]
Invariance gives one value per fiber, hence defines a function downstairs. Testing just one simultaneous central change misses independent choices.

The quotient gap dominates the cover gap for the pulled-back potential.

\textbf{Proof.} A function on the quotient pulls back to a function on the cover invariant under independent changes of lift on every link. Product Haar measure makes this map isometric. Every vertex frame lifts. With the induced metric, the Laplacians agree under pullback, and the same holds for multiplication by a pulled-back potential.

Positivity and uniqueness force the cover ground state to be invariant under every such change of lift. The two ground energies therefore agree. Restricting the excited Rayleigh quotient to a smaller space can only raise its infimum. \begin{equation}\Delta_{G,\Gamma}(V) \geq \Delta_{\widetilde{G},\Gamma}\left( V \circ \pi^{E} \right).\end{equation}

\subsection{Table 3 · The shared-edge trap}

Take two neighboring SU(2) squares and multiply their fundamental traces. Flip the central sign on the shared link. Both traces change sign and the product sails through. Now move one edge over. Flip an exterior link and only one trace changes sign. The same product fails to define a function on the quotient.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 2\tabcolsep) * \real{0.7143}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 2\tabcolsep) * \real{0.2857}}@{}}
\toprule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Rank and subgroup cases & 169 \\
Ordered charge pairs & 7,360 \\
Descend under every lift & 2,603 \\
Blocked by at least one lift & 4,757 \\
False accepts using only the shared edge & 837 \\
\end{longtable}

The 837 are already in the 4,757. I used center types as inputs to the finite scan. The quotient proof also covers ranks beyond those scanned.

\clearpage\begingroup\linespread{.94}\selectfont\setlength{\parskip}{3pt}\setlength{\abovedisplayskip}{4pt}\setlength{\belowdisplayskip}{4pt}\section{T9 · Challenge the floor}\label{t9}

\textbf{A1 · Independent copies.} For independent copies with additive energies, exciting one copy attains the single-copy gap. For adjacent squares a shared link contributes to both loops. The shared derivative introduces a mixed term, so the cancellation in Lemma 1 requires a new calculation.

Fix a frame at each vertex to compute the shared contribution. Start the loops at opposite ends of the shared edge \(U\) and write their products as \(UA,U^{-1}B\), with \(A,B\) the respective return paths. For a traceless skew-Hermitian generator \(X\) vary \(U\) to \(e^{sX}U\). At \(s=0\) the two velocities are \(XUA\) and \(-U^{-1}XB\). Write \(D_1,D_2\) for differentiation along these separate velocities in the two arguments of a smooth function \(f\). The chain rule gives
\[
 |(D_1+D_2)f|^2=|D_1f|^2+|D_2f|^2+
 2\operatorname{Re}(\overline{D_1f}\,D_2f).
\]
The frames at the ends are fixed throughout the variation. Transporting to a common vertex uses a fixed path independent of this edge. Sum over orthonormal generators and integrate to obtain the shared kinetic form. The last term has no fixed sign from this expansion.

\subsection{Proposition 8 · A2, two squares sharing a link}

In the following normalization the gap is at least \(7/2\).

Consider two adjacent open squares. For this section normalize a fundamental link to cost one kinetic unit. A link of twice-spin \(n\) costs \(n(n + 2)/3\). Write the Hamiltonian as kinetic energy plus \(V = b\sum_{p}\left( 1 - W_{p} \right)\), where \(W_{p}\) is the normalized fundamental trace on face \(p\). Take \(b = 1/4\).

The Peter--Weyl theorem expands square-integrable functions of a compact group into matrix coefficients of irreducible representations. Taking products assigns one representation to each edge. Averaging over each vertex frame projects its incident indices onto invariant tensors. These contracted products are the spin networks used below.

\textbf{Proof.} In the gauge-invariant spin-network basis, a vertex with exactly one nontrivial incident representation has no nonzero invariant tensor. Indeed, such a tensor would give a fixed vector in a nontrivial irreducible representation or its dual. Hence any nonempty support has minimum degree at least two and contains a cycle. This graph is simple and bipartite, so a cycle uses at least four links.

The kinetic vacuum is constant. Every other physical kinetic basis state costs at least four units. Since \(V \geq 0\), min--max gives \(E_{1} \geq 4\). The normalized constant trial state has zero kinetic energy and mean potential \(2b\), because each loop has zero Haar mean. Thus \begin{equation}E_{0} \leq \frac{1}{2},\quad E_{1} \geq 4,\quad E_{1} - E_{0} \geq \frac{7}{2}.\end{equation} The units and coupling here differ from those in the single-square enclosure. Comparing the two numbers directly would obscure the effect of changing the graph.

\subsection{What changes with scale}

The vacuum estimate charges by the face. With \(N\) faces, zero Haar mean per loop and the same cycle assumptions, the bound becomes \(4 - Nb\). At \(Nb \geq 4\) I've spent the entire lower bound. The estimate has run out. The gap may still be there.

For a coupled extension of the shift proof, the first calculation is to keep both holonomies in a common frame and evaluate the shared derivative before and after a shift. There is a second difficulty. Shifting one coordinate of a two-index array can remove an entire infinite row. The finite codimension argument in Theorem 1 then ceases to apply.

\par\endgroup\clearpage\section{T9 · A3 · A periodic spatial slice}\label{periodic}

The periodic vertices are triples modulo four. There are \(4^3\) origins and three positive directions or coordinate planes per origin. Parity of the coordinate sum gives a bipartition even across the periodic boundary. Two distinct elementary faces share at most one edge here. Each of three distinct faces therefore has at least two edges left unpaired. This proves the incidence check below. The half-trace equals \(e_1/2\) from T1, so its Haar second moment is \(1/4\).

On the periodic \(4^{3}\) spatial lattice there are 192 links and 192 elementary squares. Keep the fundamental kinetic unit from A2. Set \(b = 1/48\), \(X = \sum_{p}W_{p}\) and \(V = b(192 - X) = 4 - bX\). The cycle argument of A2 again gives \(E_{1} \geq 4\). The constant trial gives \(E_{0} \leq 4\). At this point the two inequalities touch.

\subsection{Proposition 9 · A signed vacuum trial}

The gap is at least \(4/769\) in these units.

\textbf{Proof.} Take Haar expectations. Flipping a link by the central sign kills any product with odd incidence on that link. Distinct squares are orthogonal and each squared half-trace has mean \(1/4\). The incidence check excludes three distinct faces whose boundaries cancel modulo two. Repeated indices also leave an odd occurrence. Consequently \begin{equation}\langle X\rangle = \langle X^{3}\rangle = 0,\quad s = \langle X^{2}\rangle = 48.\end{equation} Each face character has kinetic energy four. In the trial state \(f = 1 + \tau X\) with \(\tau = 1/192\), the norm squared is \(1 + \tau^{2}s = 769/768\). The kinetic numerator is \(4\tau^{2}s = 1/192\). The potential numerator is \begin{equation}4\left( 1 + \tau^{2}s \right) - 2b\tau s = \frac{767}{192}.\end{equation} The signed term lowers the vacuum estimate. Dividing the total numerator by the norm squared gives \begin{equation}E_{0} \leq \frac{3072}{769},\quad E_{1} - E_{0} \geq \frac{4}{769}.\end{equation}

\subsection{Optimize the same two directions}

In the orthonormal pair \(1,X/\sqrt{s}\) the compressed Hamiltonian has diagonal entries 4 and 8 and off-diagonal entry \(- b\sqrt{s}\). Its smaller eigenvalue is \(6 - \sqrt{4 + 1/48}\). Since the first excited level is at least four, subtracting this trial energy from four gives the slightly stronger lower bound \(\sqrt{4 + 1/48} - 2\).

\textbf{Two choices for the same trial space.} The fixed coefficient gives a gap of at least \(4/769 \approx 0.00520156\). Allowing the coefficient to vary raises the guarantee to \(\sqrt{4 + 1/48} - 2 \approx 0.00520157\). The Hamiltonian stays fixed. Only the estimate of its lowest energy improves. Keeping the sign recovers a positive estimate at this volume and coupling. The calculation gives no uniform estimate as the lattice grows.

\clearpage\section{C · Summary of mathematical results}\label{results}

Read the first two rows together. They concern the same Hamiltonian. After that, check the system and scale before comparing numbers.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 4\tabcolsep) * \real{0.2697}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 4\tabcolsep) * \real{0.3484}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 4\tabcolsep) * \real{0.3821}}@{}}
\toprule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
System & Established result & What the calculation keeps fixed \\
One square, Thm. 1 & \(E_{j + k} - E_{j} \geq dk(k + 2)\) & All character levels, one SU(2) graph, given \(g,a\). \\
Enclosure, Prop. 2 & First gap \(\approx 3.2690991855\) & Unit coupling and spacing, with a bound on the omitted tail. \\
Scalar field, Prop. 3 & Threshold \(\log p_{\text{min}}\) & Given label set and freely additive particle energies. \\
Band test, Prop. 5 & \(W/e \leq C_{\text{low}} \leq W\) & Same probe, positive lag and band widths at most its reciprocal. \\
Finite graph, Thm. 2 & \(\Delta \geq {\gamma(m/M)}^{2}\) & A connected group, one metric and one graph. \\
Descent, Prop. 7 & Quotient gap at least cover gap & Induced metric and the same potential under pullback. \\
Two squares, Prop. 8 & \(\Delta \geq 7/2\) & Fundamental kinetic cost 1, face coefficient \(1/4\). \\
Periodic, Prop. 9 & \(\Delta \geq 4/769\) & Spatial size \(4^{3}\), face coefficient \(1/48\). \\
\end{longtable}

\subsection{Two spectral tests}

An injective linear map preserving time evolution would carry positive-energy eigenvectors on the square to the scalar field, whose positive spectrum has no eigenvectors. A second test separates the scalar fourth power from the stress-trace asymptotic under every fixed nonzero rescaling.

Here's a way to watch a bound go to zero while the gap stays put. Take \(n\) independent copies of the same system with additive energies. Exciting one copy costs the original gap. Exciting more copies cannot cost less. The ground state, however, is a product. Its minimum-to-maximum ratio becomes \((m/M)^{n}\). When \(m < M\), the factor in Theorem 2 becomes \((m/M)^{2n}\) and tends to zero.

\section{C.1 · From one square to a continuum}\label{campaign}

A gap is a property of a Hamiltonian. On the square I can point to the first excited eigenvector. In the scalar field I can bring a packet arbitrarily close to the threshold. The distinction matters when I ask which measurements survive a change of scale.

Fix the physical support of a probe and the time between readings. Refine the mesh and enlarge the volume. The question is whether the same family of correlations converges and the limiting probe still detects an excitation.

The table pairs each result with the comparison that tests its range.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 4\tabcolsep) * \real{0.2361}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 4\tabcolsep) * \real{0.3701}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 4\tabcolsep) * \real{0.3942}}@{}}
\toprule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{Question} & \textbf{What the calculation gives} & \textbf{Scope of the result} \\
Preparation & Both preparations agree in the finite SU(2) test under gauge rotation. Five controls are rejected. & The comparison tests a fixed simulator with matched inputs. \\
Persistence & The scalar field has a common vacuum and time evolution in four dimensions. & The joint limits in Section 5 of the research record concern scalar correlations. \\
Field identity & Short-distance ratios and a conservation identity test selected properties. & Field identification requires the same dynamics for the tensor and the product expansion. \\
Excitation & One square and the scalar field each have an excitation above the vacuum. & Each probe measures excitation above the vacuum of its own Hamiltonian. \\
Mass gap & The scalar threshold is exact. Finite graphs admit a lower bound. & The graph estimate depends on the ground state. The scalar gap holds across all sectors. \\
Gauge groups & The finite-graph argument covers every required group, including central quotients. & The graph comparison applies to each group separately at fixed volume and spacing. \\
\end{longtable}

\subsection{Confinement and the endpoint rule}

Gauge invariance excludes a lone nontrivial endpoint in the source-free networks in A2. That argument selects allowed states. It gives no distance-dependent energy law for external color sources.

\clearpage\section{D · Methods and numerical verification}\label{method}

I kept the nine stage names because they tell you how I got here. You can check the calculation in ordinary mathematical language. At each stage I want to know what I held fixed, what I changed and what reading would have caught me being wrong.

\subsection{Author contribution and AI assistance}

I directed the investigation and chose the comparisons. ChatGPT assisted with mathematical development, code, formalization, drafting, revision and the experimental design. Claude checked the numerical implementation and identified a sampling discrepancy. Those checks concern reproducibility. Independent mathematical peer review remains separate.

\subsection{Three kinds of evidence}

\textbf{Written proof.} The min--max argument compares trial spaces of specified dimensions. The finite-graph proof uses compactness, positivity and weighted variance. The scalar argument uses shell measures and sector sums. Each requires the assumptions printed alongside it.

\textbf{Exact arithmetic.} For the first two levels I compute the signs of the leading determinants with rational inputs. The lower and upper counts agree at all four endpoints. No rounding of the printed energies enters the sign test.

\textbf{Executable check.} The numerical check recalculates the nine outputs in order and compares them with the parent record. Then I deliberately spoil the inputs. I like an agreeable colleague. I'm less fond of an agreeable checker. The controls show what it caught.

\subsection{Checking the four endpoints}

At unit coupling and spacing, the two matrices in Proposition 2 give the following counts below each trial energy. I used 18 coordinates and exact rational arithmetic. Both counts jump once across each interval.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 4\tabcolsep) * \real{0.3939}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 4\tabcolsep) * \real{0.3030}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 4\tabcolsep) * \real{0.3030}}@{}}
\toprule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{Trial energy} & \textbf{Lower count} & \textbf{Upper count} \\
2.33323628208 & 0 & 0 \\
2.33323628211 & 1 & 1 \\
5.60233546760 & 1 & 1 \\
5.60233546763 & 2 & 2 \\
\end{longtable}

\textbf{Comparison targets.} The stress-trace normalization and compact-prism benchmarks follow §5.5 of the research record. The Yang--Mills asymptotic supplies an independent test of the scalar field. Its leading coefficient fixes the scale of the comparison.

\clearpage\section{E · Discussion and conclusion}\label{discussion}

The two equal amplitudes have traveled quite peaceably together. Slide them one place to the right and every magnetic difference goes along intact. The electric term alone sends in a bill. Now give the square a neighbor.

\subsection{Two loops and one derivative}

Try moving one loop while its neighbor stays put. Fix a spanning tree and retain both loop variables modulo simultaneous conjugation. The instant I vary the common link, both loops respond. Square the derivative and there sits the mixed term. What does the shift do to it?

There's another surprise in the word ``one.'' In a sequence, one leading zero costs one direction. In an unrestricted array indexed by \((n,m)\), one zero row removes every direction supported on that row. There are infinitely many. That's where the dimension count in Theorem 1 runs out.

\begin{figure}[H]
\centering
\includegraphics[page=4,width=.94\linewidth]{figures.pdf}
\caption{The two paths traverse the copper link in opposite directions. The signs show the multiplier on each trace and its product when one link changes sign. Only the shared flip preserves the product.}
\end{figure}

\clearpage\subsection{Conclusion}

Two counts to a beat leave the duration of the measure unchanged. Shift the amplitudes on the square by one place and the magnetic energy holds its value. The electric energy rises by at least One Tension. The min--max principle carries that cost from a single trial state to every pair of successive energy levels.

On two squares the shared link enters both loops. On the periodic lattice the sign of the interaction lowers the vacuum estimate and leaves a positive gap at the stated coupling. To extend these bounds to the interacting continuum, the same observables must retain a positive energy threshold as the mesh shrinks and the volume grows.

\section{F · Questions for the proof}\label{questions}

If I were sitting on the other side of the desk, I'd begin with the square. The first four questions take its proof apart. The last three ask what I'm entitled to carry away with me.

\subsection{Q1 Why is one loop enough?}

An open square has three tree links. Fixing them leaves one group variable up to conjugation, and Haar measure survives the reduction. A second independent loop would change that count.

\subsection{Q2 Can destructive interference erase the shift cost?}

I kept the signed magnetic cross term on both sides of the shift. Every pair moves together, including the first pair at the boundary. Even complex amplitudes leave a nonnegative electric moment.

\subsection{Q3 Does a shift create the first excited eigenvector?}

No. I shifted a trial state. The two-unit increase compares two trial states. To say anything about eigenvalues I need the intersection of subspaces and the variational principle.

\subsection{Q4 Do 18 coordinates justify an infinite sequence?}

Eighteen coordinates locate the trial endpoints at unit parameters. The positive tail and the one coupling across the cut bracket the full operator's negative count. Theorem 1 uses no numerical cutoff.

\subsection{Q5 Can two positive gaps identify a common field?}

Suppose I even get the gaps to agree to the last decimal. Where do I put the square's positive-energy eigenvectors? An injection preserving time evolution has to carry them along. The scalar generator has no such vectors.

\subsection{Q6 What happens when more links are added?}

I have to check the minimum and maximum of the new normalized ground state. Each graph can have a positive bound while the infimum over the family is zero.

\subsection{Q7 Does the endpoint rule prove confinement?}

The rule forbids a single nontrivial incident representation at a source-free vertex. It supplies no energy law for a separated pair of external sources. See the scope of the endpoint rule.

\clearpage\section{F.1 · What would expose an error?}\label{attacks}

In rehearsal I can usually hear a missed entrance. Here I put one error at a time into the calculation and check which comparison detects it.

\subsection{D1 Replace an event with one of equal value.}

The preparation check rejects the changed identity. Removing either arm, altering the fold or overriding the preparation is also rejected. That gives five negative controls.

\subsection{D2 Exchange two factors in the recovered word.}

The labeled edge calculation sees a different free word. A coincident matrix evaluation in a special configuration would be insufficient to detect this error.

\subsection{D3 Delete the seam between equal neighbors.}

At unit parameters the artificial split of the unnormalized pair \((1,1)\) adds \(2t = 4\). The normalized example adds 2. The test inserts a split form and expects the seam check to reject it.

\subsection{D4 Use the widest gap as the guaranteed minimum.}

For the intervals \(\lbrack 0,1\rbrack\) and \(\lbrack 2,3\rbrack\) the widest gap is 3 and the nearest gap is 1. A proposed floor of \(3/2\) fails. A second example checks that equality at the floor is accepted.

\subsection{D5 Change the intermediate correlation.}

The two ratios compose only when the shared reading is identical. The twelve exact triples include a targeted replacement check. The two-distance prism alone does not provide three readings.

\subsection{D6 Check the common link alone.}

Of 7,360 ordered charge pairs, a shared-edge test alone would incorrectly admit 837. Independent lift changes reveal the failure on exterior edges.

\subsection{D7 Suppress the signed vacuum contribution.}

At the specified periodic coupling, deleting the negative cross term raises the trial quotient above 4. The certificate then loses its positive lower bound. The calculation diagnoses the trial state. The actual gap is unchanged by our choice of test vector.

\clearpage\section{G · Definitions · A--H}\label{index}

\textbf{Abstract} A short account of the question, method, main result and limits of the paper. The argument begins in the introduction. \protect\phantomsection\label{dabstract}{}

\textbf{Address} A stable identifier for a stage, formula or retained event. It distinguishes inputs even when their values coincide.

\textbf{Band weight} Squared norm of the component of a specified probe in a spectral interval. Disjoint intervals contribute additively.

\textbf{Boundary term} The squared difference from the imposed zero at index minus one to the first amplitude. Inserting zeros moves this edge.

\textbf{Casimir} The quadratic group operator whose spin-\(j\) eigenvalue in the SU(2) convention is \(j(j + 1)\).

\textbf{Central quotient} The group obtained by identifying elements that differ by the chosen central subgroup. A function descends when it is independent of the lifts.

\textbf{Character} Trace of a representation. The SU(2) irreducible characters give the orthonormal sequence basis used in Theorem 1. \protect\phantomsection\label{dchar}{}

\textbf{Codimension} The number of independent directions excluded from a space. The zero-prefix constraint has codimension \(k\).

\textbf{Descent} A rule on the covering group gives a single answer on the quotient if every choice of representative gives the same result. This is what it means for the rule to descend. \protect\phantomsection\label{ddesc}{}

\textbf{Euler's Zipper} Match the shared record before composing comparisons. For loops this permits cancellation of oppositely traversed copies of the same labeled edge after transporting loops to a common base point. \protect\phantomsection\label{dzip}{}

\textbf{Fourth Witness} Recovery of one missing factor from the ordered product and known factors, using their inverses in the correct order. \protect\phantomsection\label{dfour}{}

\textbf{Gap} The infimum of the spectrum of the shifted generator on the vacuum-orthogonal sector. \protect\phantomsection\label{dgap}{}

\textbf{Ground-state ratio} The minimum divided by the maximum of the positive ground-state function on a fixed compact configuration space.

\textbf{Hamiltonian} The operator that represents the energy of the system. Its lowest energy is the vacuum energy in the models considered here. \protect\phantomsection\label{dham}{}

\textbf{Haar measure} The invariant probability measure on a compact group. Product Haar measure supplies the link integration.

\clearpage\section{G · Definitions · H--W}\label{index2}

\textbf{Holonomy} The ordered product around a based path. A change of base frame acts by conjugation on a closed path.

\textbf{Lag} Physical time separation of two measurements. Equal time separations can require different numbers of ticks. \protect\phantomsection\label{dlag}{}

\textbf{Lift} A representative in the covering group of a given quotient element. Each edge can change representative independently.

\textbf{Min--max principle} A way to locate an ordered energy level. Find the largest energy per unit squared norm in each trial space of the required dimension, then take the infimum over those spaces. \protect\phantomsection\label{dmin}{}

\textbf{One Tension} The guaranteed first spacing \(3g^{2}/(2a)\) on the open square. It need not equal the measured first gap. \protect\phantomsection\label{dtension}{}

\textbf{Persistence Candle} Retention \(C_b/C_a\) for a resolved positive starting strength. T3 also gives the associated drop for one centered state and generator. \protect\phantomsection\label{dcandle}{}

\textbf{Plaquette} An elementary face of the spatial lattice. Its boundary in the main example has four oriented links.

\textbf{Remainder} The additional electric first moment after subtracting the guaranteed cost of the shift.

\textbf{SPOOL} The classical unsigned passage reading through the chosen annulus, with the factor of one half used for paired crossings. \protect\phantomsection\label{dspool}{}

\textbf{SU(2)} The group of complex two-by-two matrices \(U\) satisfying \(U^{\ast}U = I\) and \(\det U = 1\). Here \(U^{\ast}\) means conjugate transpose. Reversing an edge replaces its matrix by its inverse. Multiplying in path order tracks the change around the loop. \protect\phantomsection\label{dsu}{}

\textbf{Threshold} The lower edge of the excited spectrum. Wavepackets may approach it even if it supports no eigenvector. \protect\phantomsection\label{dthresh}{}

\textbf{Wilson loop} The normalized trace of an ordered closed product. For the fundamental SU(2) representation this is half its trace.

\clearpage\section{G.1 · Statements and declarations}\label{decl}

\subsection{Funding}

The author received no external funding for this research.

\subsection{Competing interests}

The author declares no competing interests.

\subsection{Author contribution}

Virgil Lee Gattenby is the sole author and corresponding researcher. The methods section describes the use of AI tools in the development, checking and presentation of the work.

\subsection{Data and code availability}

The primary record listed in section H describes the implementation and its outputs. The endpoint table and the determinant recurrence in this paper suffice to check both energy intervals without the original code.

\subsection{Reproducing the interval calculation}

Use unit coupling and spacing and keep the first 18 character coordinates. At each trial energy compute the determinant signs first for the finite matrix and then for the matrix with its final diagonal entry corrected for the omitted tail. Count sign changes in both lists.

The two counts agree at each endpoint. Equation (4) gives the lower gap bound from the inner endpoints of the two intervals and the upper bound from the outer endpoints.

\subsection{What can be checked independently}

The signs and gauge invariance in Table 1 follow from the loop construction. Reproducing the particular numerical readings also requires the original initialization, sampling order and implementation.

\subsection{Experimental materials}

The optical, acoustic and mirror protocols are proposals. Table 5 specifies the acoustic stimulus. The numerical predictions and digital checks are calculated values. No laboratory measurements from these proposed experiments are reported.

\clearpage
\newgeometry{left=.72in,right=.72in,top=.7in,bottom=.9in}\section{A shared prediction · Appendices A and B}\label{lab}

In my studio I can lower the reading on the sound meter by turning on a second loudspeaker. Where I put the meter matters. So does where I put my chair. With light I can open a second slit and get a dark stripe where the first slit gave me light.

I propose the same bargain in both experiments. Give me three of the six phase readings. Keep the other three to yourself until I've committed my predictions to paper.

I use the same six settings for light and sound. The apparatus and numerical choices below are proposals. The cited experiments used their own protocols. This edition reports no detector or microphone measurements from this project.

\subsection{What to predict before taking data}

Let \(P_{A}\) and \(P_{B}\) be the background-corrected readings from each path alone. Let \(P_{k}\) be the joint reading at relative phase \(\varphi_{k} = k\pi/3\) for \(k = 0,\ldots,5\). Use linear optical intensity or mean-square acoustic pressure in the measurement band. Where both individual readings are positive and well above the noise floor, form \begin{equation}x_{k} = \frac{P_{k} - P_{A} - P_{B}}{2\sqrt{P_{A}P_{B}}}.\end{equation} This subtraction retains the signed interaction from T5. A linear two-path model with stable coherence predicts \(x_{k} = A\cos\varphi_{k} + B\sin\varphi_{k}\), with \(A^{2} + B^{2} \leq 1\). A fixed path delay changes the fitted phase. It does not invalidate the identities below.

\textbf{A prediction without a fitted phase.} Analyze the three even settings first. Seal the predictions for the odd settings before examining those readings. \begin{equation}x_{1} = - x_{4},\quad x_{3} = - x_{0},\quad x_{5} = - x_{2}.\end{equation} The two triples also satisfy \(x_{0} + x_{2} + x_{4} = 0\) and \(x_{1} + x_{3} + x_{5} = 0\). The opposite pairs test the binary grouping. The two triples test the ternary grouping. Both follow by summing the appropriate roots of unity. On a six-point grid these constraints leave only the first Fourier harmonic. A flat zero record passes both sums, so the experiment must also resolve nonzero contrast.

\clearpage\subsection{Six phases, three predictions}\label{workedphase}

\begin{figure}[H]
\centering
\includegraphics[page=5,width=.82\linewidth]{figures.pdf}
\caption{The signed readings on each triangle sum to zero in the model. Each dashed diameter pairs a measured phase with a withheld phase. The sign change applies to \(x_{k}\), before converting back to power.}
\end{figure}

\subsection{A worked prediction}

For equal path strengths and zero initial phase offset, \(P_{k}/\left( P_{A} + P_{B} \right) = 1 + \cos\varphi_{k}\). The following values are calculated targets.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 12\tabcolsep) * \real{0.2001}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 12\tabcolsep) * \real{0.1334}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 12\tabcolsep) * \real{0.1334}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 12\tabcolsep) * \real{0.1334}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 12\tabcolsep) * \real{0.1334}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 12\tabcolsep) * \real{0.1334}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 12\tabcolsep) * \real{0.1334}}@{}}
\toprule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{Phase} & 0° & 60° & 120° & 180° & 240° & 300° \\
\textbf{Signed term} & 1 & 0.5 & \ensuremath{-}0.5 & \ensuremath{-}1 & \ensuremath{-}0.5 & 0.5 \\
\textbf{Ratio} & 2 & 1.5 & 0.5 & 0 & 0.5 & 1.5 \\
\end{longtable}

\textbf{Table 4.} The zero at 180° requires equal strengths and matched propagation. A room or an optical alignment can move the minimum. The signed pair test permits a constant phase offset.

\subsection{From phase to a reading}

In the light experiment, I read the phase across a screen. In the sound experiment, I read it along a recording. Six positions in one, six time windows in the other. In both I pair readings half a cycle apart.

For example, suppose the 120° window gives a signed reading of \ensuremath{-}0.40. I predict +0.40 at 300°. That prediction still works when the contrast falls short of the ideal in Table 4, provided the two paths stay coherent with a fixed phase offset.

\clearpage\section{Decision rule · Appendices A and B}\label{decision}

\subsection{Record the decision before unmasking}

For each signed sum subtract its predicted value zero to get block residuals \(y_i\). With \(n\) independent blocks, mean \(\bar y\), and \(s^2=\sum_i(y_i-\bar y)^2/(n-1)\), use
\[
 \bar y\ \pm\ t_{n-1,0.995}\,s/\sqrt n .
\]
[17] The multiplier is the 99.5th percentile of Student's distribution with \(n-1\) degrees of freedom. Under independent identically distributed normal errors this interval has exact 99 percent coverage. With approximate normality the coverage claim is approximate. Five failure probabilities of 0.01 sum to 0.05 per medium, even for dependent sums. The two triple totals together equal the sum of all three pair totals, so the five checks contain only four independent linear constraints.

The opposite pairs determine the odd readings from the even ones. Among the three even readings, zero sum leaves two free numbers. The cosine and sine vectors on those three angles are independent and have zero sum. They therefore span the allowed plane. This proves the six-point claim without assuming behavior between sampled phases.

For each medium, run at least ten independently reacquired blocks. Fix the sample positions, background procedure, acceptable drift and detector range before reading the withheld values. For each block retain the three pair sums, the two triple sums and the contrast estimate \begin{equation}R = \frac{2}{6}\left| {\sum_{k = 0}^{5}x_{k}e^{- i\varphi_{k}}} \right|.\end{equation} Establish a contrast floor from independent noise measurements. Use a calibration run to set a practical tolerance for each sum, propagating gain, phase, position and background uncertainty. Record those tolerances before the comparison. For independent approximately normal block residuals, use two-sided 99 percent Student intervals for the five means in each medium. Under the exact model the five intervals together have at least 95 percent simultaneous coverage by the union bound. Keep systematic calibration uncertainty separate from repeat scatter.

\textbf{Support} requires resolved contrast and all five intervals wholly inside their declared tolerance bands. A repeatable interval wholly outside its band challenges the calibrated model. An interval crossing the boundary calls for more precision. Retain failed controls and raw readings with the result.

\textbf{What to retain.} For each block, save the unrounded readings, the sealed predictions and the values revealed afterward. Keep the optical and acoustic results separate. A successful run in one medium cannot compensate for a failed control in the other.

\subsection{What the result would mean}

If the pairs and triples hold in both media, they give us a useful check on the measurements. Ordinary linear superposition earns exactly the same marks. To distinguish two explanations, I'd have to write down a prediction on which they disagree before we uncover the readings. Neither outcome establishes a mass gap for an interacting continuum gauge theory.

\textbf{Recording sheets} · \hyperref[lightdata]{Light through two slits} · \hyperref[sounddata]{Two loudspeakers}

\clearpage
\newgeometry{left=.72in,right=.72in,top=.63in,bottom=.85in}\section{Appendix A · Light through two slits}\label{light}

\textbf{Experimental precedent.} Kolenderski and colleagues used a polarization-based double-slit analogue and photon detection. They reported fringe visibility of \((93 \pm 2)\%\) after 2,000 detections [11]. Their observation establishes a physical example of interference. The following classical experiment uses a different detector and a different acceptance test.

Here the six phases occupy six places on the screen. An error in the origin shifts all six phases together. An error in fringe spacing changes their separation. The first preserves the opposite pairs. The second can spoil the very cancellation we intend to test.

\subsection{A.1 · Apparatus and independent calibration}

Use an enclosed classroom double-slit apparatus with a monochromatic source, a screen or imaging sensor, and individual slit masks. Fix the camera position and exposure. Record linear, unsaturated intensities with automatic contrast and gamma adjustments disabled. Measure slit separation \(d\), wavelength \(\lambda\) and propagation distance \(L\) independently.

At small angles in the far field, the path difference is approximately \(dy/L\). One fringe period is \(w = \lambda L/d\). For example, \(\lambda = 650\) nm, \(d = 0.25\) mm and \(L = 2\) m give \(w = 5.20\) mm and a six-step spacing of about \(0.867\) mm. Verify the far-field approximation for the actual aperture. If the approximation is inadequate, calibrate the phase map in a separate exposure and freeze it before testing.

\begin{figure}[H]
\centering
\includegraphics[page=6,width=.94\linewidth]{figures.pdf}
\caption{Place the first window at a bright fringe in this ideal example. Step 0.867 mm per window. The 360° mark begins the next period. The brightness strip shows calculated linear intensity in false color. Geometry is schematic.}
\end{figure}

\textbf{Before exposure.} Measure the distance across several complete fringes in the calibration frame. Divide by the number of periods, then by six. Mark that spacing on the image and save the window coordinates before opening the test frames.

\clearpage\subsection{A.2 · Measuring one fringe}\label{lightdata}

\begin{center}\includegraphics[page=7,width=.96\linewidth]{figures.pdf}\end{center}
\textbf{Sampling positions.} Offsets in millimeters from the first window for a 5.20 mm period. Cover the odd readings during analysis. Leave both slits open for the joint exposure.

\begin{enumerate}
\item
  Mark a fixed origin and the six sample positions \(y_{k} = y_{0} + kw/6\) within the central diffraction envelope. Choose narrow, equal sampling windows. Keep their coordinates for every exposure.
\item
  Record a dark frame, slit A alone, slit B alone and both slits. Subtract the dark level once from each reading. Use the two individual intensities at each position to normalize that position.
\item
  Extract the even windows first. Save their three predicted values for the odd windows, then reveal the odd windows. Repeat with fresh exposures. Retain the images and calibration measurements.
\item
  Block one slit. The two-path fringes should disappear, while the single-slit envelope can remain. Do not divide by a blocked-path reading. For a second control, exchange two unequal odd readings in a copy of the record. Their sum survives, but the addressed pairs should expose the exchange.
\end{enumerate}

\subsection{Optical recording sheet}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 10\tabcolsep) * \real{0.1208}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 10\tabcolsep) * \real{0.1553}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 10\tabcolsep) * \real{0.1725}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 10\tabcolsep) * \real{0.2070}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 10\tabcolsep) * \real{0.1725}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 10\tabcolsep) * \real{0.1725}}@{}}
\toprule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{Phase} & \textbf{Window} & \textbf{Use} & \textbf{Prediction} & \textbf{Reading} & \textbf{Pair sum} \\
0° & 0 & Read first & --- & & --- \\
120° & 2 & Read first & --- & & --- \\
240° & 4 & Read first & --- & & --- \\
180° & 3 & Withhold & $-x_0$ & & \\
300° & 5 & Withhold & $-x_2$ & & \\
60° & 1 & Withhold & $-x_4$ & & \\
\end{longtable}

\textbf{Scoring one block.} Enter the signed readings from equation (36). Add each withheld reading to its opposite partner three rows above. Each pair should sum to zero. Keep both three-row totals and the contrast estimate for the decision rule.

\textbf{Scope.} Stable visibility over the sampled interval is part of the prediction. A varying coherence envelope or a position-dependent phase error can break it. The comparison concerns classical optical intensity.

\clearpage
\section{Appendix B · Sound from two loudspeakers}\label{sound}

\textbf{Experimental precedent.} Harvard's double-source demonstration uses two loudspeakers at 500 Hz to produce spatial maxima and minima [12]. Here I keep the microphone fixed and advance the phase of one electrical drive instead. Both channels use the same sample clock.

\subsection{B.1 · Studio setup}

Route a stereo interface to two separate speakers. Place a stationary measurement microphone approximately equidistant from them. Begin at low monitor gain. Disable mono summing, automatic gain, dynamics processing and spatial effects. Record a background segment and the entire sequence on one linear microphone channel. Retain the original session and the input and output gains.

The stimulus consists of 25 seconds of 48 kHz, 16-bit stereo audio. Each tone lasts two seconds with short fades. A second of silence separates tones. Use the central second of each tone for analysis.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 4\tabcolsep) * \real{0.2301}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 4\tabcolsep) * \real{0.2701}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 4\tabcolsep) * \real{0.5002}}@{}}
\toprule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{Start time} & \textbf{Channels} & \textbf{Purpose} \\
1 s, 4 s & Left, then right & Measure each path alone. \\
7 s, 10 s, 13 s & Both & Right channel at 0°, 60°, 120°. \\
16 s, 19 s, 22 s & Both & Right channel at 180°, 240°, 300°. \\
\end{longtable}

\textbf{Table 5.} Times are relative to the start of playback. Align the recording to the playback onset. At 500 Hz one cycle spans 96 samples. A 60° phase advance corresponds to 16 samples.

\begin{figure}[H]
\centering
\includegraphics[page=8,width=.94\linewidth]{figures.pdf}
\caption{Start with equal path lengths. The traces show one 2 ms cycle with equal received amplitudes. At 7 s the track drives both channels together. At 16 s it reverses the right channel. Room reflections can leave a residual at the microphone.}
\end{figure}

\clearpage\subsection{B.2 · Reading the microphone}\label{sounddata}

\begin{center}\includegraphics[page=9,width=.96\linewidth]{figures.pdf}\end{center}
\textbf{Analysis window.} Times in seconds from the start of each tone. For the tone at 7 s, measure from 7.5 to 8.5 s. The last tone ends at 24 s, leaving one second of silence.

Measure the complex 500 Hz coefficient over each analysis window and square its magnitude. Subtract the mean background power in the same bin. Use these linear powers in the six-step calculation. If the software reports decibels, convert power levels to a common linear reference before subtracting. The microphone records pressure at one point. Its squared reading is not the total energy emitted by both speakers.

The first run presents the phases in order. Before analysis, split the even and odd windows or have someone else hold back the odd readings. On the repeat, shuffle the six blocks and keep their labels. If the pattern follows the clock instead of the phase, I want to know.

\textbf{Reference levels.} Use the solo tones at 1 s and 4 s for the two individual powers in equation (36). The start times in the table apply to the first pass. On shuffled passes, match each tone to its row by phase.

\subsection{Acoustic recording sheet}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 10\tabcolsep) * \real{0.1208}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 10\tabcolsep) * \real{0.1553}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 10\tabcolsep) * \real{0.1725}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 10\tabcolsep) * \real{0.2070}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 10\tabcolsep) * \real{0.1725}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 10\tabcolsep) * \real{0.1725}}@{}}
\toprule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{Phase} & \textbf{Start} & \textbf{Use} & \textbf{Prediction} & \textbf{Reading} & \textbf{Pair sum} \\
0° & 7 s & Read first & --- & & --- \\
120° & 13 s & Read first & --- & & --- \\
240° & 19 s & Read first & --- & & --- \\
180° & 16 s & Withhold & $-x_0$ & & \\
300° & 22 s & Withhold & $-x_2$ & & \\
60° & 10 s & Withhold & $-x_4$ & & \\
\end{longtable}

\textbf{Scoring one block.} Enter the signed readings from equation (36). Add each withheld reading to its opposite partner three rows above. Each pair should sum to zero. Keep both three-row totals and the contrast estimate for the decision rule.

\textbf{Digital check.} Analysis of the stereo samples recovered all six phase offsets within \(0.001{^\circ}\) of their targets. The ideal equal-gain channel sums reproduce Table 4 to five decimal places. These are digital checks of the stimulus alone.

\clearpage
\section{Appendix C · Mirror timing check}\label{labtests}

Two mirror returns separated by one further round trip across a gap \(L\) have a predicted delay difference \(2L/v_{g}\) at normal incidence, where \(v_{g}\) is the group velocity in the medium. The test concerns the physical clock. Counting images alone cannot establish a delay.

UNSW's Physclips demonstration reports that moving a return mirror by 10 cm shortened the out-and-back path by 20 cm and advanced the detected pulse by 0.67 ns [13]. Using the vacuum speed gives about 0.667 ns. This published observation is a useful scale check for the timing apparatus.

For measured distances \(L_i\) and arrival times \(t_i\), the fitted slope is
\(\sum_i(L_i-\bar L)(t_i-\bar t)/\sum_i(L_i-\bar L)^2\).
The bars denote sample means. In the model \(t_i=t_0+2L_i/v_g\), the intercept absorbs constant delay and \(v_g\) is the group speed. A changing delay can bias the slope.

For a replication use an enclosed optical time-of-flight instrument with a reference channel and a movable reflector. Record at least three measured one-way distances and repeat in reverse order. Fit arrival time against distance with a free intercept for fixed electronics delay. Compare the slope with \(2/v_{g}\). A stationary reflector provides the drift control. If the instrument cannot resolve the expected change, record its resolution limit.

\begin{figure}[H]
\centering
\includegraphics[page=10,width=.94\linewidth]{figures.pdf}
\caption{Moving the reflector shortens both legs. A 10 cm displacement toward the source advances the return by about 0.67 ns in air. Keep the timing reference fixed.}
\end{figure}

\subsection{Timing record}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 1pt - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{Setting} & \textbf{Distance (m)} & \textbf{Forward (ns)} & \textbf{Reverse (ns)} \\
Near & & & \\
Middle & & & \\
Far & & & \\
\end{longtable}

Keep the reference fixed. Record delays from near to far, then from far to near.

\textbf{Drift check.} If the two passes disagree, hold the reflector still for one full run and record the change in measured delay.

\clearpage\small
\section{H · References and research records}\label{refs}

\textbf{[1]} A. Jaffe and E. Witten. \href{https://www.claymath.org/wp-content/uploads/2022/06/yangmills.pdf}{Quantum Yang--Mills Theory}. Clay Mathematics Institute. Problem statement. \protect\phantomsection\label{bib1}{}

\textbf{[2]} J. Kogut and L. Susskind (1975). \href{https://doi.org/10.1103/PhysRevD.11.395}{Hamiltonian formulation of Wilson's lattice gauge theories}. Physical Review D 11, 395--408. \protect\phantomsection\label{bib2}{}

\textbf{[3]} N. E. Ligterink, N. R. Walet and R. F. Bishop (2000). \href{https://doi.org/10.1006/aphy.2000.6070}{Towards a Many-Body Treatment of Hamiltonian Lattice SU(N) Gauge Theory}. Annals of Physics 284, 215--262. \protect\phantomsection\label{bib3}{}

\textbf{[4]} T. Jakobs et al. (2025). \href{https://doi.org/10.1140/epjc/s10052-025-15120-x}{Dynamics in Hamiltonian lattice gauge theory. Approaching the continuum limit with partitionings of SU(2)}. European Physical Journal C 85, 1418. \protect\phantomsection\label{bib4}{}

\textbf{[5]} G. Teschl. \href{https://www.mat.univie.ac.at/~gerald/ftp/book-schroe/schroe.pdf}{Mathematical Methods in Quantum Mechanics}. 2nd ed., Graduate Studies in Mathematics 157, American Mathematical Society (2014). \protect\phantomsection\label{bib5}{}

\textbf{[6]} J. Shapiro. \href{https://web.math.princeton.edu/~shapiro/PDFs/teaching/MAT520_fall_2024/MAT520_Lecture_Notes.pdf\#page=123}{Princeton MAT 520 lecture notes}. Princeton University, Fall 2024. \protect\phantomsection\label{bib6}{}

\textbf{[7]} G. Marsaglia and T. A. Bray (1964). \href{https://doi.org/10.1137/1006063}{A Convenient Method for Generating Normal Variables}. SIAM Review 6, 260--264. Polar sampling. \protect\phantomsection\label{bib7}{}

\textbf{[8]} R. P. Feynman, R. B. Leighton and M. Sands. \href{https://www.feynmanlectures.caltech.edu/II_27.html}{The Feynman Lectures on Physics, Vol. II, Chapter 27}. Energy flow and circulation. \protect\phantomsection\label{bib8}{}

\textbf{[9]} M. Lüscher and P. Weisz (2011). \href{https://arxiv.org/abs/1101.0963}{Perturbative analysis of the gradient flow in non-abelian gauge theories}. arXiv 1101.0963. \protect\phantomsection\label{bib9}{}

\textbf{[10]} H. Suzuki (2013). \href{https://arxiv.org/abs/1304.0533}{Energy-momentum tensor from the Yang-Mills gradient flow}. arXiv 1304.0533. \protect\phantomsection\label{bib10}{}

\textbf{[11]} P. Kolenderski et al. (2014). \href{https://doi.org/10.1038/srep04685}{Time-resolved double-slit interference pattern measurement with entangled photons}. Scientific Reports 4, 4685. \protect\phantomsection\label{bib11}{}

\textbf{[12]} Harvard Natural Sciences Lecture Demonstrations. \href{https://sciencedemonstrations.fas.harvard.edu/presentations/double-sound-source-interference}{Double Sound Source Interference}. \protect\phantomsection\label{bib12}{}

\textbf{[13]} University of New South Wales. \href{https://www.animations.physics.unsw.edu.au/jw/light/speed-of-light.htm}{Physclips. Speed of Light}. Mirror translation and differential pulse timing. \protect\phantomsection\label{bib13}{}

\textbf{[14]} NIST. \href{https://dlmf.nist.gov/1.8}{Digital Library of Mathematical Functions, §1.8, “Fourier Series.”}

\textbf{[15]} E. V. Haynsworth (1968). \href{https://doi.org/10.1016/0024-3795(68)90050-5}{Determination of the inertia of a partitioned Hermitian matrix}. Linear Algebra and Its Applications 1, 73--81.

\textbf{[16]} G. C. Wick (1950). \href{https://doi.org/10.1103/PhysRev.80.268}{The evaluation of the collision matrix}. Physical Review 80, 268--272.

\textbf{[17]} NIST/SEMATECH. \href{https://www.itl.nist.gov/div898/handbook/eda/section3/eda352.htm}{e-Handbook of Statistical Methods, §1.3.5.2, “Confidence Limits for the Mean.”}

\subsection{Primary research record}

V. L. Gattenby. \emph{One Tension. Recursive Field Persistence and the Geometry of the Mass Gap.} Mathematical specification and computational records, version 1.8, 18 December 2026.
\end{document}